\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\ifdefined\XeTeXversion\else
\usepackage[utf8]{inputenc}
\fi
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{literatureproposition}{Proposition}
\newcommand{\PP}{\mathsf{PP}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\CH}{\mathsf{CH}}
\newcommand{\GP}{\mathsf{GapP}}
\newcommand{\cnt}{\#\mathsf P}
\newcommand{\eqp}{\mathsf C_{=}\mathsf P}
\newcommand{\tree}{\mathcal T}
\newcommand{\hist}{\mathcal H}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ind}[1]{\mathbf1_{\{#1\}}}

\newcommand{\rd}{\operatorname{rnd}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\one}{\mathbf1}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\title{Multiset Equality of Counting Functions\\and the Counting Hierarchy}
\author{Nuutti Kuosa}
\date{17 December 2026}
\hypersetup{pdftitle={Multiset Equality of Counting Functions and the Counting Hierarchy},
            pdfauthor={Nuutti Kuosa}}
\begin{document}
\maketitle
\begin{abstract}
Given two circuits, count the accepting suffixes for each prefix and compare the two multisets of counts. We prove completeness for $\eqp^{\PP}$ under deterministic polynomial-time many-one reductions, even for blocks of equal length. Consequently, a majority machine with a multiset-equality oracle captures the third level of the counting hierarchy. The main construction is an integral Laurent polynomial that tests a vector of hidden sums for zero. Multiplying Gaussian binomial expansions before coefficient extraction permits a single recursive call for all the low bits of several rounded sums. The same proof applies to every fixed number of nested blocks.
Two further reductions address testing all small cut sets and equality of
prediction ranks, including Problem~6 of Ben Daniel. Independent results on extremal distances and
odd types address his Problems~8 and~7.
No separation or collapse of the counting hierarchy is claimed.
\end{abstract}

\noindent\textbf{Organization.}
Sections~\ref{sec:question}--\ref{sec:rank} concern exact tests and
complexity. Sections~\ref{sec:distance}--\ref{sec:window} form a separate
study of causal distance. For balanced functions on $N$ fair bits,
agreement at any fixed positive rank permits maximum disagreement
$1/2-(1+o(1))/(2N)$. The next correction changes order at rank two.
At odd height $2t+3$, exactly two rank-$t$ classes of unordered
types have size five and none is larger, for all $t\ge1$.
We also characterize the growth of the rank compatible with the
sharp leading term. These claims can be checked without any
arithmetic filter.
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{The question and the reduction}\label{sec:question}

Let $\hist$ ask whether two Boolean circuits $A,B$ on pairs $(x,y)$ have the same multiset of row sums,
\[
  \{\!\{\,\#\{y:A(x,y)=1\}:x\in\{0,1\}^t\,\}\!\}
  =
  \{\!\{\,\#\{y:B(x,y)=1\}:x\in\{0,1\}^t\,\}\!\}.
\]
The two circuits have common block lengths $t,b$ and $y$ ranges over all $b$-bit words. A row of sum zero is an occurrence. All input wires are explicit.
In the terminology of the project, $\hist$ is the multiset problem $E_2$.
The notation below separates this language from a hierarchy of classes.

Set $C_0=\mathsf P$, $C_{d+1}=\PP^{C_d}$,
$Z_{d+1}=\eqp^{C_d}$ and $\CH=\bigcup_d C_d$.
These are the standard counting-hierarchy and gap-function conventions
\cite{Wagner,FFK}. A superscript denoting a class permits a fixed language
in that class as oracle.
A gap is a sum of signs in $\{-1,0,1\}$ over fixed-length polynomial-bit strings, with polynomial-time evaluation and the indicated oracle. The tests for $\PP$ and $\eqp$ are respectively strict positivity and equality to zero. Products of polynomially many gaps use independent strings. A polynomial-bit weight uses a sign and a copy index less than its absolute value. Tagged sums use unique zero padding of inactive fields. We will use $Z_d\subseteq C_d$ via $1-g^2>0$.

\begin{theorem}\label{th:main}
The language $\hist$ is complete for $Z_2=\eqp^{\PP}$ under deterministic
polynomial-time many-one reductions, even with two equally long blocks.
Moreover
\[
  \PP^{\hist}=C_3,\qquad
  \cnt^{\hist}=\cnt^{C_2},\qquad
  \GP^{\hist}=\GP^{C_2},\qquad
  \NP^{\hist}=\NP^{C_2}.
\]
For every fixed $d\ge1$, the analogous equality of unordered trees of
height at most $d$ specified by prefix circuits is $Z_d$-complete.
All four oracle identities hold at those heights with $\tree_d$ in place
of $\hist$ and levels $d+1,d$ in place of $3,2$.
\end{theorem}

Ben Daniel~\cite[Theorem~5.7 and Problem~2]{BD} gives a first-level
hardness result, a first-level classification for a logarithmically short
block, and the general upper bound $\eqp^{\eqp}$. This upper bound
already equals $Z_2$ by the exact transcript argument in
Section~\ref{sec:heights}. Problem~2 asks about multiset equality of gap
values with both blocks linear. A gap $A_x-B_x$ of two counts on $b$-bit
witnesses becomes the count $A_x+(2^b-B_x)$ by using an extra selector
bit. The common shift preserves equality of multisets, and every count
is already a gap. The new hardness result therefore gives the matching
classification for the problem in Problem~2. It also determines the
classification for specified cuts as explained in
Section~\ref{sec:heights}.

\paragraph{Related complete problems.}
Fournier, Malod and Mengel~\cite[Introduction and Theorems~3.1 and~4.3]{FMM}
discuss the historical scarcity of natural complete problems for $\eqp$
with reference to Hemaspaandra and Ogihara~\cite[p.~293]{HO}. They
classify the coefficient-zero test for arithmetic formulas and
multiplicatively disjoint circuits at level $Z_1$ and the threshold
test for support size at level $C_2$. The following comparison theorem
also follows from their reduction.

\begin{literatureproposition}[Consequence of Fournier, Malod and Mengel~\cite{FMM}]
Deciding whether two integer arithmetic formulas compute polynomials
with the same number of nonzero monomials is $Z_2$-complete under
deterministic polynomial-time many-one reductions.
\end{literatureproposition}
\begin{proof}
For membership, the degree is bounded by the size of each formula, so
an exponent vector has a polynomial-bit encoding. Testing whether its
coefficient is nonzero is in $\PP$ by their Theorem~3.1. The equality
test therefore compares two $\cnt^{\PP}$ functions.

For hardness, let $g\in\GP^{\PP}$ and apply the exact transcript argument
of Lemma~\ref{lem:transcript}. On its common address set $\{0,1\}^u$,
define two predicates by
\[
  E_\pm(x,i)\ \Longleftrightarrow\
  \sigma(x,i)=\pm1\ \text{and}\ h(x,i)=0.
\]
Each is an $\eqp$ test: the gap $h(x,i)^2+\ind{\sigma(x,i)\ne\pm1}$
vanishes exactly on the corresponding addresses. Since $g$ is the
difference of the two counts, $g(x)=0$ holds exactly when the numbers
of addresses satisfying the complementary $\mathsf C_{\ne}\mathsf P$
tests agree. Write each nonzero gap test as $A_i-B_i\ne0$ for counts
on $b$-bit witnesses. By using a selector bit to count $A_i+(2^b-B_i)$,
and introducing gate-value variables with a unique extension for each
accepting witness, obtain a 3-CNF $F$ with $\#_y F(i,y)\ne\ell$ as its
test, where $\ell=2^b$. Delete tautological clauses and repeated
literals, keeping the variable lists. Add unit clauses on fresh counted
variables to the 3-CNF
with fewer clauses, one variable per added clause. Every satisfying
assignment extends uniquely by setting each new variable to true.
Thus the two formulas have a common clause count $c$ and the same
counts as before for each address.

The proof of \cite[Proposition~4.2 and Theorem~4.3]{FMM} turns each
3-CNF into an arithmetic formula. The clause construction applies to
clauses of at most three literals, including the added units. If a
clause has $v$ true literals, the factor $1+Z_j+Z_j^2$ raises $Z_j^v$
to degree three in exactly one way for $1\le v\le3$.
The designated monomial
$\prod_{a=1}^u X_a^{i_a}\prod_{j=1}^c Z_j^3$ for address $i$ has
coefficient $\#_y F(i,y)-\ell$. The proof of Theorem~4.3 adds a
formula with positive coefficients on exactly the nondesignated
monomials in the range $X_a$-degree at most one and $Z_j$-degree at
most five. This fills the background because the only subtraction
affects the designated coefficients. Thus each support size is its
number of addresses passing the nonzero test plus the common offset
$2^u(6^c-1)$. Equality of the sizes is equivalent to $g(x)=0$.
The added clauses and arithmetic formulas have polynomial size, and
the thresholds $\ell$ on either side have polynomial bit length.
\end{proof}

The contribution here is hardness of equality of the entire
histogram of counts. Exact guesses of oracle counts are a standard
way to certify an adaptive history. For the connection between
oracles and counting quantifiers see Tor\'an~\cite{Toran}. A
designated multiplicity alone is easy to express using nested counting
quantifiers. Our reduction makes the entire signed histogram vanish
in a yes-instance. The simultaneous zero test supplies this step.

\subsection{The only arithmetic interface needed}

A polynomial below is given by two circuits. An \emph{outer} address chooses a sign and explicit integer slopes. Its intercept is a sum of signs over a second, \emph{inner}, address. Neither circuit can ask for the result of that sum.

\begin{theorem}[Simultaneous zero test]\label{th:filter}
For $m\ge1$ put $M=2^m$ and $\ell=\ell(m)=(m+1)^2$. Uniformly in $1^m$, two circuits
of size polynomial in $m$ present a Laurent polynomial
\begin{equation}\label{eq:rep}
 Q_m(\mathbf X,Y)=\sum_\alpha s_\alpha
    Y^{b_\alpha}\prod_{i=1}^{\ell}X_i^{a_{\alpha i}},
 \qquad b_\alpha=\sum_\beta v(\alpha,\beta).
\end{equation}
The first circuit emits $s_\alpha\in\{-1,0,1\}$ and all slopes in signed binary.
The second emits $v(\alpha,\beta)\in\{-1,0,1\}$. Both address lengths
are polynomial in $m$. For all integer vectors $|g_i|\le M$,
\begin{equation}\label{eq:test}
 Q_m(Y^{g_1},\ldots,Y^{g_\ell},Y)\ne0
                  \quad\Longleftrightarrow\quad \mathbf g=\mathbf0.
\end{equation}
Here $Y$ is a formal variable. The circuits are generated in deterministic
polynomial time.
\end{theorem}

Only the first coordinate is needed at the top. Why ask for $\ell$ coordinates?
An exact coefficient will involve nearest integers to scaled sums. We guess
the counts of their low bits. The errors in all these guesses must vanish
together. The multivariate version permits one smaller test of this entire
vector. A separate recursive copy for each bit would give no polynomial
bound by this argument.

\subsection{Two blocks, assuming Theorem~\ref{th:filter}}

\begin{lemma}[Exact transcripts]\label{lem:transcript}
For $d\ge1$, each $g\in\GP^{C_d}$ has a presentation
\begin{equation}\label{eq:transcript}
 g(x)=\sum_i \sigma(x,i)\ind{h(x,i)=0},\qquad
 0\le h(x,i)\le 2^m,\qquad h\in\GP^{C_{d-1}},
\end{equation}
where $\sigma$ is an ordinary polynomial-time sign and $m$ is a polynomial
bound in $|x|$. There is exactly one valid transcript for each original path.
The same is true with unsigned signs for a counting machine.
\end{lemma}
\begin{proof}
Represent each oracle query $q$ by an acceptance count $N(q)$ relative to
$C_{d-1}$, compared with a known threshold. This representation follows by
adding one bit to a signed path and accepting on two, zero or one choices
according as the sign is positive, negative or zero. Include in $i$ the
original path and the guessed \emph{exact} counts in order. Compute the next
query and final sign from the guesses. Use fixed polynomial bounds on the
number and width of all fields for every possible history. Assign malformed
strings sign zero and $h=1$. For a valid format put
\[
 h(x,i)=\sum_{\text{issued queries }q_j}(N(q_j)-n_j)^2,
\]
where $n_j$ is the guess. Unused fields must be zero. This is a gap of the
stated type. Its size bound follows from the path lengths and query bound.
At the first incorrect count the corresponding square is positive, even
when that guess happened to give the correct decision bit. Thus exactly
the true transcript survives. Free padding of random bits \emph{inside}
a threshold representation, with the corresponding threshold adjustment,
does not give extra encodings of a transcript or of the original path.
\end{proof}

For the upper bound give rows of the two circuits signs $+1,-1$. If $z_i$
is the count of row $i$, and $w_z$ is the signed multiplicity of label $z$, then
\[
   \sum_z w_z^2=\sum_{i,j}s_i s_j\ind{z_i=z_j}.
\]
Equality of two counts is in $\PP$. This ordered-pair gap vanishes exactly
for equal multisets, giving $\hist\in Z_2$.

For hardness test $g(x)=0$ for $g\in\GP^{\PP}$. By~\eqref{eq:transcript}
and~\eqref{eq:test} the signed histogram
\begin{equation}\label{eq:hist}
 \sum_{i,\alpha}\sigma(x,i)s_\alpha
      Y^{b_\alpha+a_{\alpha1}h(x,i)}
       =g(x)Q_m(\one,Y)
\end{equation}
vanishes precisely when $g(x)=0$. Each exponent on the left is an
ordinary gap. Indeed the intercept uses the inner circuit, and the slope
is explicit. Represent these gaps on a common $b$-bit witness field.
For each signed witness, accepting two, one or zero completions for
signs $+1,0,-1$ gives the count $2^b$ plus the exponent. One further
reserved accepting assignment gives a positive label. This shifts all
exponents by the same $2^b+1$. Both tables use the same addresses
$(i,\alpha)$. For a positive term place its label in the left table
and zero on the right, and reverse this rule for a negative term. A zero
term puts zero on both sides. Equal total row counts force equal zero
multiplicities once the positive histograms agree. Extra ignored prefix bits
repeat rows, and extra ignored suffix bits multiply labels by a common power
of two. Padding the shorter block gives equal lengths. All these operations
are deterministic circuit constructions.

We may even insist that both truth tables are balanced. Given rows of counts
$c_x$ on a suffix with $D$ assignments, add two suffix bits that must both
be zero for acceptance. Add one prefix bit selecting that result or its
complement. The two counts per old row are $c_x$ and $4D-c_x$. The table
is balanced and the labels at most $D$ give exactly the old histogram.
Equalize the widths afterwards.

To obtain the oracle identities, take $g\in\GP^{C_2}$ and apply
Lemma~\ref{lem:transcript} with $d=2$. Its transcript error $h$ belongs
to $\GP^{\PP}$, so $h(x,i)=0$ reduces to one $\hist$ query by the
hardness just proved. A signed path emits $\sigma(x,i)$ on an affirmative
answer and zero otherwise. The unique exact transcript for each original
path preserves the entire gap. This proves $\GP^{C_2}\subseteq\GP^{\hist}$,
and the same argument with unsigned paths gives $\cnt^{C_2}\subseteq
\cnt^{\hist}$. Strict positivity yields $C_3\subseteq\PP^{\hist}$
and, for unsigned counts, $\NP^{C_2}\subseteq\NP^{\hist}$.
All reverse inclusions use $\hist\in Z_2\subseteq C_2$.
This proves the first part of Theorem~\ref{th:main} once the arithmetic
construction is verified. The factor $Q_m(\one,Y)$ in~\eqref{eq:hist}
is used solely to test whether the signed histogram vanishes.

\section{One coefficient calculation for the whole vector}\label{sec:det}

The crucial point in this construction is the \emph{order} of two operations.
We multiply all remaining univariate factors first. Only then do we request
a coefficient. Extracting a coefficient separately for each input coordinate
would give too many simultaneous rounding tests for our recursion.

Write $F_s(Y)=\prod_{a=1}^s(1-Y^a)$, $F_0=1$, $A_s=F_M/F_s$ and
$\tau(s)=s(s+1)/2$. Put $f=2\ell$ and take
\begin{equation}\label{eq:det}
 D_m(\mathbf X,Y)=F_M^f
        \prod_{i=1}^{\ell}\prod_{a=1}^M(X_i-Y^a)(1-X_iY^a).
\end{equation}
For $g_i>0$ the first binomial with $a=g_i$ vanishes after the
substitution $X_i=Y^{g_i}$. For $g_i<0$ the second binomial with
$a=-g_i$ vanishes. At the zero vector $D_m(\one,Y)=F_M^{2f}$.
The product has exponentially many binomials. Its direct subset expansion
therefore fails the address-length requirement for growing $m$.

\subsection{Collecting the univariate factors}

The finite Gaussian binomial identity gives
\begin{equation}\label{eq:gauss}
 F_M\prod_{a=1}^M(X-Y^a)
    =\sum_{r=0}^M(-1)^r X^{M-r}Y^{\tau(r)} A_r A_{M-r}.
\end{equation}
Indeed, the elementary symmetric sum of degree $r$ in $Y,\ldots,Y^M$
equals $Y^{\tau(r)}F_M/(F_r F_{M-r})$. To check the identity by induction,
separate choices including $M$ from those omitting it. After putting
the two terms over the common denominator the numerator uses
$(1-Y^{M-r})+Y^{M-r}(1-Y^r)=1-Y^M$.
The two endpoint cases have one choice each. Multiplying by $F_M$ gives
\eqref{eq:gauss}. Replacing $X$ by $X^{-1}$ and multiplying by $X^M$
gives the identity for $F_M\prod_a(1-XY^a)$ with $X^r$ instead of $X^{M-r}$.

\paragraph{Why raw coefficients are too large.}
With $M,r,k$ in binary the function $[Y^k]\genfrac{[}{]}{0pt}{}{M}{r}_Y$ does not
belong to $\GP$. Its values can have exponentially many bits.
Indeed, for even $r\ge2$ take any $M\ge3r$ and put $k=r^2+r/2$.
The coefficient counts partitions of $k$ fitting in an
$r$ by $(M-r)$ rectangle. Choose one part from each pair
$\{2i-1,2i\}$ for $1\le i\le r$, with the larger part chosen in
exactly $r/2$ pairs. These choices give distinct partitions
of $k$ and hence
\[
  [Y^{r^2+r/2}]\genfrac{[}{]}{0pt}{}{M}{r}_Y\ \ge\ \binom r{r/2}
      \ \ge\ \frac{2^r}{r+1}.
\]
The last bound holds because the central binomial coefficient is the
largest of the $r+1$ coefficients summing to $2^r$. In particular,
taking $M=3r$ gives values of $\Omega(r)$ bits on inputs of length
$O(\log(r+1))$. Every $\GP$ function, including every $\cnt$ function,
has polynomial-bit values. The obstruction concerns representing
the exact coefficient as one gap. The construction below instead
represents the entire polynomial using signed paths with implicit
exponents.

Choose $r_{i,+},r_{i,-}\in[0,M]$ independently and use $j$ to run over
these $f$ indices. Define
\[
 a_i=M-r_{i,+}+r_{i,-},\quad d(\mathbf r)=\sum_j\tau(r_j),\quad
 \delta_a=\sum_j(\ind{a>r_j}+\ind{a>M-r_j})\quad(1\le a\le M).
\]
Since $A_s=\prod_{a>s}^M(1-Y^a)$, the expansion becomes
\begin{equation}\label{eq:minor}
 D_m=\sum_{\mathbf r}(-1)^{\sum_j r_j}Y^{d(\mathbf r)}
       \prod_i X_i^{a_i}\prod_{a=1}^M(1-Y^a)^{\delta_a}.
\end{equation}
All $f$ indices are retained even if two tuples have the same slopes.
For example at $M=4$ and one coordinate, $r_+=1$, $r_-=2$ give
the term $-X^5Y^4(1-Y^2)(1-Y^3)^3(1-Y^4)^4$.
Sorting the $2f$ suffix endpoints gives the step table of $\delta$,
with $0\le\delta_a\le2f$. By a geometric sum on each suffix, for
$0<|\theta|\le\pi$,
\begin{equation}\label{eq:delta}
 \left|\sum_a\delta_a\cos(a\theta)\right|
 \le 2f\min(M,\pi/|\theta|).
\end{equation}

\subsection{A common multiplier}

We use the following consequence of Belov and Konyagin's explicit
sine-series theorem \cite[Theorem~0.3]{BK}, proved in
Appendix~\ref{app:kernel}.
Logarithms are binary unless written $\ln$.

\begin{lemma}[Positive cosine tables]\label{lem:kernel}
For $M=2^m$, choose nonnegative trigonometric polynomials at dyadic
lengths $1\le t\le M$,
\[
 T_t(\theta)=c_{t,0}+\sum_{a=1}^t c_{t,a}\cos(a\theta),\qquad
 4 T_t(\theta)\ge\min(t,\pi/|\theta|)\quad(0<|\theta|\le\pi).
\]
Their coefficients are integers with $c_{1,1}=1$ and
$1\le c_{t,a}\le c_{t,0}\le A$ for $1\le a\le t$, with a computable
common bound $A=O((m+1)^5)$. All the step tables, including the endpoints
and heights of their constant ranges, are generated in polynomial time.
\end{lemma}

Define
\begin{align}
 u_a&=8f c_{M,a}, & U(Y)&=\prod_{a=1}^M(1-Y^a)^{u_a},\nonumber\\
 S_{\mathbf r}(Y)&=\prod_{a=1}^M(1-Y^a)^{u_a+\delta_a},
 &D_0&=\sum_{a=1}^M a(u_a+2f).
 \label{eq:positive}
\end{align}
All multiplicities of $S_{\mathbf r}$ are nonnegative, and
$\deg S_{\mathbf r}\le D_0\le 10 f A M^2$. The multiplicities have a
polynomial-size step table. By~\eqref{eq:delta} and Lemma~\ref{lem:kernel},
\begin{equation}\label{eq:cos}
  \sum_a(u_a+\delta_a)\cos(a\theta)\ge-8f c_{M,0}
\end{equation}
for every real angle, using continuity and periodicity.

We have expressed $U D_m$ as a signed sum of the explicit monomials
in~\eqref{eq:minor}, each multiplied by one $S_{\mathbf r}$. We will
represent a further common multiple of these polynomials. A direct
roots-of-unity formula could require about $M^2$ samples. To make the
next recursive width smaller, we need each indivisible rounding operation
to use only $M\poly(m)$ samples.

\section{Short sums of residues}\label{sec:poles}

The next step creates a rational function with poles at roots of unity.
Two properties are essential. Its degree at infinity must be negative.
The possible orders of its poles must all be within a polynomial factor of
one another. The latter property will control denominators.

\subsection{A single scale}

For now let $S$ denote an input product as in~\eqref{eq:positive}, or a
product of the type $P$ below from another scale. Its degree is at most $D$.
Choose a dyadic $n'$ with $N=4n'\le M$ and
\[
 L=\max\left(1,\frac{n'}{2^{\lceil\log(2A)\rceil}}\right),\qquad
 B=N/L,\quad R=2c_{n',0},\quad H=1+\lfloor D/(n')^2\rfloor .
\]
Here $R$ denotes a pole bound. Thus $B$ is an integer at most $16A$. Define $v_a$ by
\begin{equation}\label{eq:wave}
 V_0+\sum_{a=1}^N v_a\cos(a\theta)
  =2(1-\cos(3n'\theta))T_{n'}(\theta)+R T_L(\theta),
 \qquad V_0=R(1+c_{L,0}).
\end{equation}
Use the two products
\begin{equation}\label{eq:wp}
 W(Z)=\prod_{a=1}^N(1-Z^a)^{v_a},\qquad
 P(Z)=\prod_{a=1}^N(1-Z^a)^{R c_{N,a}}.
\end{equation}
The first term on the right of~\eqref{eq:wave} gives coefficient $2c_{n',a}$
at $1\le a\le n'$, $-R$ at $3n'$, and $-c_{n',a}$ at $3n'\pm a$.
Consequently $v_a\ge-R$ and $PW$ is an integer polynomial of constant
coefficient one. The step tables still have polynomial size.

The signed degree of $W$ before including $R T_L$ is
\[
 2\sum_{a=1}^{n'} a c_{n',a}
 -6n'\left(c_{n',0}+\sum_{a=1}^{n'}c_{n',a}\right)\le-4(n')^2-3n'R .
\]
If $L>1$, the remaining cost is at most $RA L^2\le(n')^2/2$.
If $L=1$, the cost is exactly $R$ since $c_{1,1}=1$. Hence
$\sum a v_a\le-3(n')^2$, making $F(Y)=W(Y^H)S(Y)$ strictly proper.
Also $\deg P\le RA N^2$.

At any primitive $d$th root the order of vanishing of $W$ is
$\sum_{d\mid a}v_a$, with a negative value signifying a pole. Average
the first term of~\eqref{eq:wave} over the $d$ equally spaced angles.
Nonnegativity and constant term $R$ give a lower bound $-R$ on its
nonconstant coefficients summed over multiples of $d$. When $d\le L$
the coefficient at $d$ from $R T_L$ adds at least $R$. Thus a pole is
possible only for $L<d\le N$, with multiplicity at most $R$. This counts
\emph{all} factors at the root. Substitution $Z=Y^H$ preserves these
orders at nonzero preimages, and $S$ can only decrease a pole order.

\subsection{One small integer for all the partial fractions}\label{sec:crt}

Write $\Phi_d$ for the monic cyclotomic polynomial. Put
\[
 F_d(Y)=\Phi_d(Y^H)^R,\qquad C=(B!)^{4RB}.
\]
For $L<d\le N$ the $F_d$ are monic, have constant coefficient one and
have pairwise disjoint root sets. By factoring the binomials and using the
order bounds we have
\[
 F(Y)=\frac{G(Y)}{\prod_{L<d\le N} F_d(Y)},\quad G\in\ZZ[Y],
 \qquad \deg G<\sum_d\deg F_d.
\]
We deliberately include unused factors. For $r\ge0$ define
\begin{equation}\label{eq:lambda}
 \lambda_{d,r}=-C\!\!
 \sum_{\substack{0\le u<Hd\\\gcd(u,d)=1}}
 \Res_{Y=\exp(2\pi\ii u/(Hd))}\big(F(Y)Y^{-r-1}\big).
\end{equation}

\begin{lemma}\label{lem:crt}
Every $\lambda_{d,r}$ is an integer and
$[Y^r]C F(Y)=\sum_{L<d\le N}\lambda_{d,r}$ in the series at zero.
The number of bits of $C$ is polynomial in $m$.
\end{lemma}
\begin{proof}
For distinct $d,e$ and a prime $p\mid e/\gcd(d,e)$, let
$a=\operatorname{lcm}(d,e/p)$. Then $e\mid pa$ and $e\nmid a$.
The sum $\sum_{h=0}^{p-1}Z^{ha}$ vanishes at all primitive $e$th roots
and equals $p$ at all $d$th roots. Division by monic integer polynomials
shows $p\in(\Phi_d,\Phi_e)$ in $\ZZ[Z]$. Interchanging $d,e$ covers the
primes of $d/\gcd(d,e)$ as well. If two distinct primes occur, the ideal
contains one. Otherwise one index is a prime-power multiple of the other,
with prime $p\le B$.

Substitute $Y^H$ into the identities and raise to exponent $2R-1$.
Every term contains at least $R$ copies of one factor. Therefore
$(F_d,F_e)$ contains one or $p^{2R-1}$, respectively. For fixed $d$ at
most $2B$ other indices can have an integral ratio in either direction.
Multiplying the identities modulo $F_d$, the required integer factors
divide $(B!)^{4RB}$. Thus for some $A_d\in\ZZ[Y]$,
\[
   A_d\prod_{e\ne d}F_e\equiv C\pmod{F_d}.
\]
This construction bounds $\log C\le4RB^2\log B$ independently of the
number of roots or the degree of a cyclotomic polynomial.

Let $J_d$ be the remainder of $A_dG$ modulo $F_d$. It has integer
coefficients. The polynomials $CG$ and $\sum_d J_d\prod_{e\ne d}F_e$
agree modulo each $F_d$, hence modulo their product over $\QQ$. Both
have degree below the product degree. Consequently
\[
 C F(Y)=\sum_d J_d(Y)/F_d(Y).
\]
Each fraction has integral Taylor coefficients at zero. Its $r$th
coefficient is the residue of $Y^{-r-1}J_d/F_d$ at zero. Strict properness
makes the residue at infinity zero. The other fractions are regular at
the roots of $F_d$, precisely the distinct points in~\eqref{eq:lambda}.
The residue sum formula gives~\eqref{eq:lambda} with the displayed minus sign.
\end{proof}

The polynomials $G,A_d,J_d$ serve only to prove integrality. The algorithm
does not compute them. In particular no discriminant is needed.

\section{The cost of one numerical summand}\label{sec:numeric}

There are exponentially many roots. The algorithm receives just one root
index, a coefficient index and the signed step tables. The required cost is
polynomial in their bit lengths and the requested precision. The decisive
estimate is a bound on the product as a whole. Multiplying bounds for
individual reciprocal factors could lose exponentially many bits.

\begin{lemma}\label{lem:numeric}
Retain the scale conditions of Section~\ref{sec:poles}. The step table of
$S$ has polynomially many ranges of nonnegative integer multiplicities.
Both endpoints and heights have polynomial bit length in $m$. Its nonconstant
cosine sum is at least $-A_S$ for an explicit nonnegative integer $A_S$
polynomially bounded in $m$. The positive integer $H$ and the nonnegative
index $r$ have polynomial bit length.
For a root index in~\eqref{eq:lambda}, the individual residue, including
the factor $-C$, has magnitude at most $2^{\poly(m)}$ and can be
approximated to absolute error $2^{-p}$ in deterministic time polynomial
in $m+p$. The same conclusion holds for $P$ evaluated at one root of unity
of polynomial-bit order.
\end{lemma}

\subsection{Local analytic control}

Write the factors of $F$ as $(1-Y^a)^{w_a}$, keeping repeated frequencies
as separate entries. They come in a polynomial number of ranges with
$a=i$ or $a=Hi$ for consecutive integers $i$. Put
\[
 K=\max(1,\max a),\qquad U_1=1+\sum_a |w_a|.
\]
Both have polynomially many bits and can be computed from the ranges.
Take $A_1=A_S+V_0$. The right-hand side of~\eqref{eq:wave} at $H\theta$
is nonnegative, so the contribution from $W(Y^H)$ to the cosine sum is
at least $-V_0$. Thus $\sum_a w_a\cos(a\theta)\ge-A_1$ for every $\theta$.
Use the same $\rho\in(0,1)$ in every factor. Taking the real part of
$\log(1-\rho\ee^{\ii a\theta})=-\sum_{h\ge1}\rho^h\ee^{\ii ha\theta}/h$
gives an absolutely convergent expansion
\begin{equation}\label{eq:damping}
 \ln\prod_a |1-\rho\ee^{\ii a\theta}|^{w_a}
 =-\sum_{h\ge1}\frac{\rho^h}{h}\sum_a w_a\cos(ha\theta)
 \le A_1\ln\frac1{1-\rho}.
\end{equation}

Set $Q=Hd$, $\zeta=\exp(2\pi\ii u/Q)$ and
\[
 G_*(z)=2\pi\ii C\,\zeta^{-r} z^R
       F(\zeta\ee^{2\pi\ii z})\,\ee^{-2\pi\ii rz}.
\]
The coefficient $[z^{R-1}]G_*$ is $C$ times the required residue before
the minus sign, by the change of variable $Y=\zeta\ee^{2\pi\ii z}$.
The pole at zero is removed by $z^R$. Any zero of a binomial has
$z=j/a-u/Q$ for some integer $j$. For $z\ne0$ this gives
$|z|\ge1/(aQ)\ge1/(KQ)$. Define
\[
 T=128U_1Q,\qquad t=128(K+r+1)T,\qquad
 D_-=\lfloor N/d\rfloor\max_a |v_a|.
\]
Here $t=2^{14}(K+r+1)U_1Q>KQ$ and $t\ge2^{14}\max(K,r)$.
Thus $G_*$ is holomorphic on a neighbourhood of the closed disk
$|z|\le1/t$. Throughout this disk,
\begin{equation}\label{eq:circle}
 |G_*(z)|\le 2^8(1+C)T^{A_1} t^{D_-}\le 2^{B_0},
\end{equation}
where $B_0$ is the bit length of the middle integer.

On $|z|=1/t$ apply~\eqref{eq:damping} at $\theta=2\pi u/Q$ with
$\rho=1-1/T$. The damped product is at most $T^{A_1}$. For a
binomial of frequency $a$ put $b=2\pi\ii az$. We have
$|b|\le2\pi K/t<1/16$, so the exponential series gives
\[
  |\ee^b-1|\le |b|\ee^{|b|}\le 8K/t,\qquad
  |\ee^b-1|\ge |b|-|b|^2\ee^{|b|}/2\ge |b|/2\ge a/t .
\]
Here $\ee^{1/16}\le16/15$ and $2\pi(16/15)<8$.

For $\zeta^a\ne1$, the chord length is at least
$2\sin(\pi/Q)\ge4/Q$, whence $|1-\rho\zeta^a|\ge4/Q-1/T\ge3/Q$.
The relative change from the damped to the actual binomial is bounded by
\[
 \left|\frac{1-\zeta^a\ee^b}{1-\rho\zeta^a}-1\right|
 \le \frac{Q}{3}\left(\frac1T+\frac{8K}{t}\right)
 \le \frac{17}{6144U_1}<\frac1{128U_1}.
\]
If the ratio is $1+\eta$ with $|\eta|\le\epsilon\le1/2$, then
$|\ln|1+\eta||\le-\ln(1-\epsilon)\le2\epsilon$.
Summing with weights $|w_a|$ gives a total of less than $1/64$, so
these binomials increase the product by a factor at most $\ee$.

For $\zeta^a=1$, the ratio of moduli is between $Ta/t$ and
$8KT/t\le1/16$. Only negative weights can increase the product.
Such weights come from $W(Y^H)$, and
$\zeta^{Hi}=1$ is equivalent to $d\mid i$ since $\gcd(u,d)=1$.
Their total absolute weight is at most $D_-$, so their cost is at most
$t^{D_-}$. This argument counts repeated frequencies separately,
including when a factor from $S$ also vanishes there.

The remaining factors in $G_*$ have moduli $2\pi C$, $1$, $t^{-R}$
and $|\ee^{-2\pi\ii rz}|\le\ee^{2\pi r/t}<2$. Thus on the boundary
\[
 |G_*(z)|\le 4\pi\ee C T^{A_1}t^{D_--R}
              \le 2^8(1+C)T^{A_1}t^{D_-}.
\]
The maximum modulus principle proves~\eqref{eq:circle} on the disk.
The exponents in the bounding integer are polynomially bounded:
$A_1=A_S+R(1+c_{L,0})$ and $D_-\le B(2+R)A$ by~\eqref{eq:wave}.
The bases have polynomial bit length. The bounding integer and its bit
length $B_0$ can therefore be computed exactly in polynomial time.
Cauchy's bound now gives
\begin{equation}\label{eq:cauchy}
 |[z^j]G_*|\le 2^{B_0}t^j .
\end{equation}
In particular the desired coefficient has the asserted magnitude.

\subsection{Products at a regular point on the unit circle}\label{sec:moment}

Let $\xi=\ee^{2\pi\ii u'/Q'}$ be a point at which no active binomial
vanishes. With $T'=128U_1Q'$, the same argument with zero displacement gives
\begin{equation}\label{eq:regular}
 |F(\xi)|\le \ee(T')^{A_1}.
\end{equation}
The product $P$ has the same bound with its own parameters, since its cosine
sum is bounded below by $-Rc_{N,0}$. In evaluating $P$ a vanishing factor
returns zero. Existence of such a factor is checked by counting multiples
of the reduced order in each interval.

For a constant range of factors the residues of their arguments take the
form $u_i=(a i+c)\bmod Q'$ for $0\le i<n_0$. For $0<u<Q'$ use
\[
 1-\ee^{2\pi\ii u/Q'}=
    2\sin(\pi u/Q')\,\ee^{\ii\pi(u/Q'-1/2)}.
\]
The phase in multiples of $\pi$ is rational and can be reduced modulo two
exactly. We approximate the sum of the log moduli by polynomials on dyadic
intervals. Here are details of the compressed summation.

\paragraph{Exact moments.}
For arbitrary integers $a,c$, modulus $q_0\ge1$ and length $n_0\ge0$, let
\[
  R(q_0,n_0,a,c;z)=\sum_{0\le i<n_0} z^{u_i},
       \qquad u_i=(ai+c)\bmod q_0 .
\]
Compute $M_h=\sum_{i<n_0}u_i^h$ through degree $D'+1$, with $M_0=n_0$.
Reduce $a,c$ modulo $q_0$. An empty or constant progression is immediate.
If $2a>q_0$, reverse the progression, replacing $a,c$ by
$q_0-a,(c+a(n_0-1))\bmod q_0$. We now have $1\le a\le q_0/2$.
Writing $an_0+c=q_0v+e$ with $0\le e<q_0$ gives
\[
 (1-z^a)R(q_0,n_0,a,c;z)
 =z^c-z^e+(1-z^{q_0})R(a,v,-q_0,c-q_0;z).
\]
Indeed, telescope the terms $z^{u_i}-z^{u_i+a}$.
At the $j$th wrap, $i+1=\lceil(q_0j-c)/a\rceil$ and the new
residue is $(c-q_0j)\bmod a$. This contributes
$(1-z^{q_0})z^{u_{i+1}}$ for $1\le j\le v$, including any
wrap on the step to $i+1=n_0$.

Put $z=\exp(t)$ formally and let $M'_h$ be the child moments.
Equating $k!$ times the coefficients of $t^k$ for $1\le k\le D'+2$ gives
\[
 ka M_{k-1}=e^k-c^k+
  \sum_{j=0}^{k-1}\binom{k}{j}q_0^{k-j}M'_j
 -\sum_{j=0}^{k-2}\binom{k}{j}a^{k-j}M_j .
\]
Every division is exact. The child needs the same degree, the length
does not increase and the modulus at least halves. Pascal's rule and
successive powers give $O((D'+2)^2\log(2q_0))$ arithmetic operations.
After the initial reductions all operands have
$O(\log(n_0+2)+(D'+2)\log(2q_0))$ bits, by bounding each moment by
$n_0 q_0^h$ and the sums by the binomial theorem.

For an integer $0\le c_0\le Q'$, take $q_0=Q'$ and replace $c$ by $c-c_0$.
Translate the resulting residues back by adding $c_0$ without reduction,
using the binomial theorem on their moments. This gives moments of
$u_i+Q'\ind{u_i<c_0}$. Subtract the original power sums from the new ones
in degrees $h+1=1,\ldots,D'+1$. The differences are
\[
 \sum_{\nu=0}^h\binom{h+1}{\nu}
          (Q')^{h+1-\nu}\sum_{u_i<c_0}u_i^\nu .
\]
This triangular system has diagonal $(h+1)Q'$. Solve successively, then
subtract two prefixes for any residue interval.

\paragraph{Approximating the logarithm.}
Set $x=\min(u,Q'-u)/Q'$. Split $(0,1/2]$ into the intersections with
$[2^{-j},2^{1-j})$ for $1\le j\le\lceil\log Q'\rceil$, ignoring
points below $1/Q'$. Each band uses at most two residue intervals, with the
midpoint counted once. Approximate
\[
 \ln(2\sin(\pi x))=\ln x+\ln(2\pi)+
             \ln\big(\sin(\pi x)/(\pi x)\big).
\]
The log series for $x$ about the center of the uncut band has relative
displacement at most $1/3$. The sine series divided by its argument
approximates a value in $[2/\pi,1]$. Keep the approximation within
$[1/2,3/2]$, then use the log series about one. For error $2^{-P'}$ a
sufficiently large absolute constant times $P'+1$ terms in each series
suffices by the geometric tails and the derivative bound on the last log.
Compute constants to $O(P'+\log Q'+1)$ bits, for example by Machin's
arctangent formula for $\pi$ and the series for
$2\operatorname{arctanh}((x-1)/(x+1))$ after extracting powers of two.
The resulting degrees are $O((P'+1)^2)$. Coefficients and common
denominators have polynomial bit length by the explicit factorials,
dyadic scales and polynomial powers in the compositions. Sum these rational
polynomials exactly by the moments just computed.

For absolute error $2^{-b}$ in $F(\xi)$ take
$J_0=3+A_1\lceil\log T'\rceil$ and
$P'=b+J_0+\lceil\log U_1\rceil+16$.
The log error is at most $U_1\,2^{-P'}$ and the true modulus at most
$2^{J_0}$. If the computed natural log is below $-(b+5)$, return zero.
Otherwise its magnitude is polynomially bounded. Compute its exponential
and the unit phase to $b+J_0+8$ places after the binary point by their
convergent series with range reduction. For example reduce by an integer
multiple of $\ln2$, allowing $O(b+J_0+1)$ extra bits for rescaling.
The derivative of the exponential along the log error interval is bounded
by $2^{J_0+1}$. These bounds give the required absolute error in polynomial
time, including when a very negative log would make direct exponentiation
expensive.

\subsection{Recovering a residue from regular samples}\label{sec:interpolation}

Use the deterministic cosine table rule of Appendix~\ref{app:kernel}.
At width $m$ and scale $j$ of Section~\ref{sec:repeat}, fix
$n=2R_j=4c_{n'_j,0}$. This is a function of $m,j$ and is the same
at every root of that scale, including removable poles. The analysis
below works for any $n\ge R$ of polynomial magnitude in $m+p$. The interpolant has
degree at most $n-1$, so $n\ge R$ lets us recover its coefficient of
degree $R-1$. At $n=R$ this is its leading coefficient.
With more samples we can recover the same coefficient from a higher-degree
interpolant and take a larger step. For the nodes $1,\ldots,n$ put
\[
 L_l(X)=\prod_{\substack{1\le j\le n\\ j\ne l}}\frac{X-j}{l-j},
 \qquad w_l=[X^{R-1}]L_l(X).
\]
Interpolating $X^j$ shows that
$\sum_{l=1}^n w_l l^j=\ind{j=R-1}$ for $0\le j<n$.
The weights have common denominator $(n-1)!$, because
$|\prod_{j\ne l}(l-j)|=(l-1)!(n-l)!$ divides $(n-1)!$.
All the weights can be computed in $O(n^2)$ integer operations by forming
$\prod_{j=1}^n(X-j)$ and dividing it by $X-l$ for each $l$.
The coefficients and denominators have $O(n\log(n+1))$ bits.

The sum of the absolute coefficients of $\prod_{j\ne l}(X-j)$ is
$\prod_{j\ne l}(j+1)\le(n+1)!$. Summing the resulting bounds on $|w_l|$
and using the binomial theorem gives
\[
 \sum_{l=1}^n|w_l|\le (n+1)!\frac{2^{n-1}}{(n-1)!}
 =n(n+1)2^{n-1}.
\]
Let $W$ denote this upper bound. Its binary length is $O(n)$, so it
can be used in the step and precision formulas with polynomial-size
integers. When $n=R$, one can use $W=R$,
since the weights are leading coefficients and have absolute value at
most one.

Choose $\delta=2^{-h}$, where
\[
 h=\max\left\{1+\lceil\log(nt)\rceil,\,
    \left\lceil
    \frac{B_0+p+4+\lceil\log(W(nt)^n)\rceil}{n+1-R}
    \right\rceil\right\}.
\]
Thus $nt\delta\le1/2$. The samples at $z=l\delta$ give points
$\xi_l=\zeta\exp(2\pi\ii l\delta)$ on the unit circle, with common
denominator $Q'=Q2^h$. These real displacements keep the samples on the
unit circle, where the evaluation method of Section~\ref{sec:moment}
applies. No binomial vanishes at those points by the zero separation.
Consider
\begin{align}
 &\delta^{1-R}\sum_{l=1}^n w_l G_*(l\delta)\nonumber\\
 &\hspace{12mm}=C\delta\sum_{l=1}^n w_l l^R
            \big(2\pi\ii\,\xi_l^{-r}F(\xi_l)\big).
 \label{eq:interp}
\end{align}
For the Taylor polynomial through degree $n-1$, the first line gives
$[z^{R-1}]G_*$ exactly. By~\eqref{eq:cauchy} the discarded tail is at most
$2^{B_0+1}(nt\delta)^n$ at each sample. Therefore its contribution is at
most
\[
 2^{B_0+1}W(nt)^n\delta^{\,n+1-R}\le 2^{-p-3}.
\]
In particular, doubling the number of samples from $R$ to $2R$ changes
the exponent of $\delta$ from $1$ to $R+1$.

For numerical evaluation use the second line of~\eqref{eq:interp}.
Its absolute weights sum to at most $C\delta W n^R$. Approximate each
parenthesis to absolute error $2^{-b}$, where
$b=p+12+\lceil\log(1+CWn^R)\rceil$. Its contribution to the error
in the sum is then at most $2^{-p-12}$.
At the sample points,~\eqref{eq:circle} and $l\ge1$ give
\[
 |F(\xi_l)|=\frac{|G_*(l\delta)|}{2\pi C(l\delta)^R}
 \le 2^{B_0+Rh}.
\]
For the calls to Section~\ref{sec:moment} at these interpolating
points $\xi_l$, use $J_*=\min\{J_0,B_0+Rh\}$ as the magnitude exponent.
The error analysis uses only an upper bound on the magnitude. At other
regular points, including the Fourier samples in
Section~\ref{sec:repeat}, use the bound in~\eqref{eq:regular} with
the parameters of the product being evaluated. For the interpolating
samples, evaluate $F(\xi_l)$
to error $2^{-b-8}$ and the factor $2\pi\ii\,\xi_l^{-r}$ to error
$2^{-b-J_*-8}$. Multiplying and rounding each component to $b$ fractional
bits gives the required $2^{-b}$ error. The weighted sum of these
dyadics can be computed exactly with denominator
$2^{h+b}(n-1)!$. Rounding its components to $p+2$ fractional bits
adds at most $\sqrt{2}\,2^{-p-3}$ to the error. The total is less than
$2^{-p}$.

The integers $h,b,J_*$ and the bit length of $Q'$ are bounded by
polynomials in $m+p$. Taking $n=2R$ gives
$h=O((B_0+p)/(R+1)+\log(2Rt))$. The $n$ samples are evaluated within
one residue summand. In particular they contribute a single value to
an integer request in Section~\ref{sec:repeat}. The proof uses the
uniform pole bound $R$. At a removable pole the exact residue is zero,
and the same absolute-error guarantee applies.
This proves Lemma~\ref{lem:numeric}.

\paragraph{Four and eight samples.}
At width $m=2$, use the short cosine tables from
Appendix~\ref{app:kernel} and take all Gaussian indices equal to zero.
For $(d,u,r)=(3,1000,13)$ the parameters are
$R=4$, $Q=5403$, $T=457\,137\,024$, $B_0=34\,079$ and
$t=422\,350\,725\,021\,696$. At the same error target $2^{-17}$,
the formulas give
\[
\begin{array}{c|r|r}
 \text{Samples } n & \text{Step exponent } h & J_*=B_0+Rh\\ \hline
 4 (comparison) & 34\,305 & 171\,299\\
 8 (construction) &  6\,906 &  61\,703
\end{array}
\]
The four-sample row uses $W=R$ and the eight-sample row uses
$W=n(n+1)2^{n-1}$. These exponents bound the sample magnitudes used
to set the evaluation precision.

\section{Reducing all list lengths at once}\label{sec:repeat}

The previous step replaces a product by a proper rational function. To get
back a polynomial we multiply by $P$, which leaves one more coefficient
to compute. We now repeat the step on that specific $P$. The number of
summands of a single integer request is what must shrink. The number of
tuples of requests may be exponentially large.

Take $m\ge2$ for the recursive case and set
\[
 b=\lceil\log(m+2)\rceil,\quad k=\left\lceil\frac m{2b}\right\rceil,\quad
 m_j=m-jb,\quad n'_j=2^{m_{j+1}},\quad N_j=4n'_j\quad(0\le j<k).
\]
In particular $m/2-b\le m_k\le m/2$. Apply Section~\ref{sec:poles}
at each scale $n'_j$. Use $S^{(0)}=S_{\mathbf r}$ with the common bound
$D_0$ in~\eqref{eq:positive}. At every remaining stage put
$S^{(j)}=P_{j-1}$, $D_j=\deg P_{j-1}$. These determine
$H_j,L_j,B_j,R_j,W_j,P_j,C_j$ independently of the chosen Gaussian indices.
At $j\ge1$ the input cosine bound follows from $R_{j-1}T_{N_{j-1}}\ge0$.
At every scale all positive frequencies and total absolute weights have
polynomial bit lengths. The bound $N_j/d\le B_j$ ensures that
Lemma~\ref{lem:numeric} applies.

Let $a_0=1$, $a_{j+1}=a_jH_j$ and set
\[
 E(Y)=\prod_{j<k}\big[C_j (W_jP_j)(Y^{a_{j+1}})\big],
 \qquad U_*=D_0+\sum_{j<k}a_{j+1}\deg P_j.
\]
Each bracket in $E$ is a polynomial with constant coefficient $C_j>0$.
Since the signed degree of $W_j$ is negative, $\deg(ES_{\mathbf r})\le U_*$.
By Lemma~\ref{lem:crt} the Taylor expansion of
$C_j W_j(Z^{H_j})S^{(j)}(Z)$ at zero has coefficient
$\sum_{d_j}\lambda_{j,d_j,r_j'}$ at $Z^{r_j'}$.
Multiplying these identities with $Z=Y^{a_j}$ gives, for $0\le t\le U_*$,
\begin{equation}\label{eq:series}
 [Y^t](ES_{\mathbf r})=
 \sum_{\substack{a_k i+\sum_{j<k}a_jr'_j=t\\
         L_j<d_j\le N_j,\ 0\le r'_j\le U_*\\
         0\le i\le\deg P_{k-1}}}
   [Z^i]P_{k-1}(Z)\prod_{j<k}\lambda_{j,d_j,r'_j}.
\end{equation}
The indices $r'_j$ here are unrelated to the selected rows.
Each $P_j$ except the last occurs exactly once as input of the next stage.
For example with two stages the product of the two series is
$C_0 W_0(Y^{H_0})S_{\mathbf r}(Y)\cdot
 C_1 W_1(Y^{H_0H_1})P_0(Y^{H_0})$.
Only $P_1(Y^{H_0H_1})$ remains to multiply. Although the series may be
infinite, they have no negative powers. The truncation in~\eqref{eq:series}
is therefore exact.

\subsection{Integer requests}

The last coefficient in~\eqref{eq:series} is a Fourier average. Let $J_F$
be the least power of two greater than $\deg P_{k-1}$. For
$\omega=\exp(2\pi\ii/J_F)$ it equals
\[
 J_F^{-1}\sum_{l=0}^{J_F-1}
            \operatorname{Re}\big(\omega^{-li}P_{k-1}(\omega^l)\big),
\]
by orthogonality and the strict degree bound. To evaluate one Fourier
slot, apply Section~\ref{sec:moment} to $P_{k-1}(\omega^l)$ and add
$-2li/J_F$ to its phase in units of $\pi$ before approximating the
unit factor. This is exact rational phase arithmetic. A vanishing
product contributes zero. Division by $J_F$ is exact on the resulting
dyadics. Let $J$ be the least power of two at least $M$, $J_F$ and
every $2H_jN_j$. The factor two
also covers Appendix~\ref{app:unit}.
Each of the $k+1$ integers in a summand of~\eqref{eq:series} is a sum
of $J$ real numbers, padded by zeros. Use the real parts of the terms
in~\eqref{eq:lambda}, including $-C_j$, and include the normalization in
the Fourier terms.

\subsection{Size estimates and the base threshold}\label{sec:bounds}

For $m\ge2$ we have $2\le b\le m$. If $m<2b$, then $k=1$ and
$m_k=m-b\ge0$. Otherwise $m_k\ge m/2-b\ge0$.
In both cases $m_k\le m/2$. Consequently all $n'_j,L_j$ are positive
integers, and $N_j\le M$. From $D_0\le 10fAM^2$ and
$D_j\le2A^2 N_{j-1}^2$ for $j>0$, we obtain
\[
  D_j\le 2^{2m_j}\poly(m),\qquad
  H_j\le 1+2^{2b}\poly(m)=\poly(m).
\]
In particular $2H_jN_j\le M\poly(m)$, and
$\deg P_{k-1}\le 32 A^2\,2^{2m_k}\le 32A^2 M$. Thus $J/M$ is polynomially
bounded. As $k=O(m/\log(m+1))$ and $\log H_j=O(\log(m+1))$, both $a_j$
and $U_*$ have $O(m)$ bits. In particular every coefficient index
in~\eqref{eq:series} meets the bit hypothesis of Lemma~\ref{lem:numeric}.

\subsection{Rounding within a block}

A request for the integer $a$ uses exactly $M/2$ equal blocks, each of
length $h_{\mathrm{blk}}=2J/M$. This is a power of two, so use the
precision parameter $p=m+2+\log h_{\mathrm{blk}}$ for each slot, giving
absolute error $2^{-m-2}/h_{\mathrm{blk}}$.
Fix one deterministic implementation of the numerical procedures above,
including series truncations and rounding conventions. Its inputs are
the width, the request data and the slot index. The data in
\eqref{eq:series} identify a residue request by its scale $j$, the Gaussian
indices $\mathbf r$ and $(d_j,r'_j)$, or a Fourier request by the
coefficient index $i$. The normalization option in Appendix~\ref{app:unit},
when used, is part of the request data. Padding slots return zero.

Write $\widetilde a_\tau$ for the resulting dyadic at position $\tau$
in a request. The integer at block index $i$ is the fixed function
\[
  x_i=\rd\left(2^m
     \sum_{\tau=ih_{\mathrm{blk}}}^{(i+1)h_{\mathrm{blk}}-1}
        \widetilde a_\tau\right),
  \qquad \rd(x)=\lfloor x+1/2\rfloor .
\]
The sum and this rounding are exact on the dyadics. The block function
uses $h_{\mathrm{blk}}$ slot calls and is computable in polynomial time. The total error satisfies
\begin{equation}\label{eq:round}
 \left|a-2^{-m}\sum_{i<M/2} x_i\right|
   \le (M/2)\,2^{-m}(1/4+1/2)=3/8.
\end{equation}
This procedure rounds dyadics only. It never tests an exact real for a
tie, and it never reads the sum over all blocks. Integrality of each
separate request is what makes the error bound sufficient.

\section{Eliminating all rounding by one recursive call}\label{sec:child}

Put $q=m$. We require only $q$ low bits for each of $k+1$ requests.
As $k=\lceil m/(2b)\rceil\le m-1$ for $m\ge2$, the child has enough
coordinates even in the first recursive case,
\begin{equation}\label{eq:room}
                    (k+1)q\le m^2=\ell(m-1).
\end{equation}
At $m=2$, for example, there are two requests of two bits each, and
the child has four coordinates.
For each request put
\[
 Z_h=\sum_{i<M/2}\left\lfloor x_i/2^h\right\rfloor \ (0\le h\le q),\qquad
 e_h=Z_h-2Z_{h+1}\ (0\le h<q).
\]
Each $e_h$ is a sum of $M/2$ bits. This holds for negative $x_i$ by taking
bit $h$ of $x_i\bmod 2^{h+1}$. For example, the low three bits of $-3$
give $(1,0,1)$, with high quotient $-1$ and $-8+1+4=-3$.
Telescoping and~\eqref{eq:round} give the exact integer
\begin{equation}\label{eq:bits}
       a= Z_q+\rd\!\left(2^{-q}\sum_{h<q}2^h e_h\right).
\end{equation}
The high signed sum $Z_q$ can be used as a path weight. Its value need
never be inspected.

For each term of~\eqref{eq:series}, guess the low-bit counts
$\widehat e_h\in[0,M/2]$ in canonical binary for all $k+1$ requests.
Replace $e_h$ by these guesses in~\eqref{eq:bits}. The second term is
now explicit. A signed path chooses either a block and a copy
of its signed quotient, or a copy of the explicit rounding term. Independent paths give their products across
requests. The vector $\mathbf g$ of all discrepancies $e_h-\widehat e_h$
has coordinates in $[-M/2,M/2]$ even on false guesses. Pad it with zeros
to length $m^2$, using~\eqref{eq:room}.

\paragraph{Inductive identity.}
For each tuple use a single child factor
\[
  Q_{m-1}(Y^{g_1},\ldots,Y^{g_{m^2}},Y).
\]
By induction every incorrect
tuple contributes the zero polynomial. For each fixed coefficient address
exactly one tuple is correct, independently of the signed paths. That
tuple contributes the intended product of integers times the same
$Q_{m-1}(\one,Y)$. Summing first over the guesses and paths, then over
the coefficient addresses and the Gaussian indices, gives
\begin{equation}\label{eq:child}
 Q_m(\mathbf X,Y)=E(Y)\,U(Y)\,D_m(\mathbf X,Y)\,Q_{m-1}(\one,Y).
\end{equation}
This equality holds after summation. A path is never required to decide
that its guesses are correct. Every common factor on the right is nonzero
in the integral domain of Laurent polynomials. Thus~\eqref{eq:test} follows
from~\eqref{eq:det}.

For $m=1$ use the direct subset expansion of $D_1$ in~\eqref{eq:det}.
It has $M=2$, $\ell=4$ and $2fM=32$ binomials counting multiplicities.
The signed choices give explicit intercepts and slopes. This small base
case does not make the construction practical at larger widths. Even the
polynomial bounds on a single arithmetic operation can be very large.
\paragraph{Realizing the two addresses.}
A local outer record consists of the Gaussian indices, $t$ and one tuple
of indices from~\eqref{eq:series}, all guesses and all the signed choices
in~\eqref{eq:bits}. Its sign is $(-1)^{\sum_j r_j}$ times those path signs.
Its slopes are $M-r_{i,+}+r_{i,-}$ and its direct exponent is
$d_0=t+d(\mathbf r)$.
All fields, signs and format checks use polynomial time on explicit bits.
Use the negative real part of $[z^{R-1}]G_*$ for a residue slot,
with the factor $C$ already in $G_*$. At a given width fix all
field sizes. For instance, take a common magnitude bound $\Lambda$ for
slots from $2^{B_0}t^{R-1}$ in~\eqref{eq:cauchy} and $2^{J_0}$ for
the Fourier values. Use $Q\le H_jN_j$, $r\le U_*$,
$D_-\le B_j\max|v_a|$, $u_a+\delta_a\le u_a+2f$ and the largest
permitted scale multiplier. These table bounds do not require enumerating
tuples. Then $|x_i|\le Mh_{\mathrm{blk}}\Lambda+1=2J\Lambda+1$
suffices for every block.
Both circuits use the block function of Section~\ref{sec:repeat}.
For each request and block index $i$, the first uses $x_i$ for the
signed quotient $\lfloor x_i/2^q\rfloor$ when choosing a high part.
The second reads a low bit of $x_i$ when representing an actual bit
count in a discrepancy. The block function depends only on the width,
the request data and the block index. Thus the high sum $Z_q$ and
the low counts $e_h$ in~\eqref{eq:bits} refer to the same sequence
of block integers, independently of guesses and signed paths.
Given a child record with slopes $a'_i$ and hidden intercept $b'$, the
combined term has the product of the two signs, the local slopes and
intercept
\begin{equation}\label{eq:unroll}
                 d_0+b'+\sum_i a'_i g_i .
\end{equation}
The child slopes are explicit. For the summand $a'_i g_i$, its actual
bit-count branch selects one block and emits $\operatorname{sgn}(a'_i)$
when the required bit is one and a copy index is less than $|a'_i|$.
The guessed-count branch instead selects an index below the guessed
count and a copy index below $|a'_i|$, emitting
$-\operatorname{sgn}(a'_i)$. Inactive fields are zero in each branch.
The signed sum is therefore exactly $a'_i(e_h-\widehat e_h)$ for
the bit count at coordinate $i$, and zero for padded coordinates.

Concatenate the local outer records, one per width down to the base case.
The first circuit checks the records locally, multiplies their signs and
emits the top slopes. Invalid encodings have sign zero. Unroll~\eqref{eq:unroll}
in the second circuit. A tag selects one local direct exponent, one local
discrepancy with its adjacent child slope, or the base exponent. Unused
fields have unique zero padding. The child intercept is added with
coefficient one. There is no copy of its entire computation for each
discrepancy. The record chain has length at most $m$, each record costs a
fixed polynomial in $m$, and all local integer algorithms are uniform.
Unrolling their polynomial-time computations gives the stated two Boolean
circuits. Even the net intercept has $O(m)$ bits since the direct shifts,
slopes and discrepancy values are at most $2^{O(m)}$ in absolute value,
and only polynomially many products of one slope and one discrepancy
are added. This completes the proof of Theorem~\ref{th:filter}.

\section{Fixed heights and the isolation question}\label{sec:heights}

For $\tree_d$, an instance is a pair of rooted unordered trees of height
at most $d$. Each bit of a child slot is an explicit input wire. Shorter fields can
be extended by declaring slots with a nonzero extra bit absent. A circuit on the
path of slot addresses decides whether the next child exists. The root is
present and a path must pass every prefix test. A child with no children
is still an occurrence. Numerical addresses are invisible to isomorphism.
At $d=1$ the language compares two ordinary counts. At $d=2$ it is
equivalent to $\hist$ by the positive-label encoding of Section~\ref{sec:question}
on present children and zero on absent slots.

\subsection{Representing a common integer direction}

For membership, take the signed difference of the root multiplicities at
each child type. The sum of their squares is a gap over ordered pairs of
children using a $\tree_{d-1}$ oracle for type equality. Starting from
$d=1$ this gives $\tree_d\in Z_d$.

For hardness we prove a stronger inductive invariant. Identify the children
of a tree with their multiplicity vector indexed by child types. Fix an external input and a polynomial index length. For a uniform family
$g_i\in\GP^{C_{d-1}}$ indexed by strings of this length,
we construct pairs of trees of height at most $d$ whose root vectors have
difference
\begin{equation}\label{eq:common}
                 A_i-B_i=g_i\Delta_d
\end{equation}
for a nonzero vector $\Delta_d$ over $\ZZ$ common to all indices at these
fixed data. All circuits receive the
family index as data. For $d=1$ use positive and negative paths as leaves,
so $\Delta_1$ is a unit vector.

Suppose $d\ge2$. Apply Lemma~\ref{lem:transcript} with $d-1$ to get
$g_i=\sum_j\sigma_{ij}\ind{h_{ij}=0}$, $h_{ij}\in\GP^{C_{d-2}}$,
with a common width $m$. Use the first coordinate of the same filter
for every $i,j$. Apply induction \emph{once}, to the joint family of keys
\[
  z_{ij\alpha}=a_{\alpha1}h_{ij}+b_\alpha,\qquad
  z_{*\alpha}=b_\alpha .
\]
They are gaps relative to $C_{d-2}$. The extra indices $*\alpha$ supply
the reference labels even if no transcript survives. For each key index
$u$ induction gives two vectors $A'_u,B'_u$ with
$A'_u-B'_u=z_u\Delta_{d-1}$. Turn these signed differences into actual trees
$T_u$ by pooling children. Use the root vector
\begin{equation}\label{eq:pool}
       A'_u+\sum_{v\ne u}B'_v
            =\sum_v B'_v+z_u\Delta_{d-1}.
\end{equation}
A slot chooses a source $v$, uses the positive tree if $v=u$ and the
negative tree otherwise, then follows that tree's ordinary addresses.
The source is not part of the child type. Pooling creates no new layer.
The common vector is nonzero and the group is torsion-free, so the resulting
types agree exactly when the keys agree.

For root pair $i$, issue $T_{ij\alpha}$ as a child on the side indicated
by $\sigma_{ij}s_\alpha$, omitting zero signs. For each $j$ the signed
multiplicities are obtained by replacing exponents in the specialized
polynomial by the types in~\eqref{eq:pool}. They vanish for $h_{ij}\ne0$.
Otherwise they equal $\sigma_{ij}\Delta_d$, where
\[
      \Delta_d=\sum_\alpha s_\alpha [T_{*\alpha}]\ne0 .
\]
Here $[T]$ is unit mass at the type of $T$, and nonvanishing follows
from the injective label map and $Q_m(\one,Y)\ne0$.
This proves~\eqref{eq:common}. All index lengths and gate counts grow
by a polynomial per induction step. The number of steps is fixed.
Thus the zero test for $g_i$ reduces to $\tree_d$, completing
the completeness statement of Theorem~\ref{th:main}. For any computation
in $\cnt^{C_d}$ or $\GP^{C_d}$, apply Lemma~\ref{lem:transcript}
with $d$. Test its transcript error for zero by the many-one reduction
to $\tree_d$ just proved. One affirmative oracle check per path suffices
and preserves the exact count or signed sum. Positivity gives the
$\NP$ and $\PP$ assertions, respectively. All reverse simulations use
$\tree_d\in C_d$. The identities use the outer nondeterministic or
majority computation to guess the transcript. For deterministic
simulation, already at $d=1$ Green~\cite{Green} gives an oracle $O$
for which $\oplus\mathsf P^O\not\subseteq\mathsf P^{\eqp^O}$.
The class $\mathsf P^{\PP^O}$ can find witness counts by binary search
and hence can compute their parity. Thus a deterministic simulation
of $\PP$ by $\tree_1$ would require a nonrelativizing argument.

\paragraph{How this applies to the motivating problem.}
Here is a substitution in a separate result of the fixed-divisor project.
It is not a premise of any proof in this manuscript. Suppose one uses the
earlier classification for a fixed finite map $A$ having a single periodic
state and maximum distance $h\ge2$ to that state. Its statement for
a target given by a successor circuit on a binary interval is completeness
of deciding $B\cong A\times X$ for
$\mathsf{coNP}^{\PP^{\tree_{h-1}}}$, with at most one quotient up to
isomorphism. The new identity rewrites this as
$\mathsf{coNP}^{C_h}$-completeness. For example, the chain
$3\mapsto2\mapsto1\mapsto0\mapsto0$ uses $\mathsf{coNP}^{C_3}$.
Existence and exact count then have the same zero-one value.
The outer universal test remains. This application assumes that separate
division theorem and makes no substitution at height one.

\subsection{Cuts and the conditional collapse}

A Boolean circuit on $d$ consecutive blocks with $d-1$ specified cuts
is a full tree of choices. Permutations of children may depend on the
preceding prefix. Keep every prefix through depth $d-1$ and only accepting
leaves at the last block. The number of rejected leaves at each last
prefix is determined by the common block width. Thus equality up to these
nested permutations is exactly rooted isomorphism of the two encoded trees.

Conversely, reserve two extra slots in each block, with common widths large
enough on both sides. Invalid ordinary slots and unused padding have
all-zero completions. On the final block accept on valid slots and the
first reserved slot. At earlier blocks give the first reserved slot an
all-one completion. At any present node the second reserved slot gives an all-zero
completion. Upon entering a constant subtree ignore all remaining address
bits. The encoding of a present node with at least one block left is
nonconstant, even for an empty child list. At the final step subtract one
from the count to recover its degree. At earlier steps discard constant
children to recover the valid children inductively. This is decided by
following one explicit path. This construction concerns a given set of
cuts. It does not impose equality simultaneously for every possible set
of cuts.

Put $\mathcal E_0=\mathsf P$, $\mathcal E_{d+1}=\eqp^{\mathcal E_d}$,
as in~\cite{BD}. The exact transcript lemma gives
$\GP^{C_d}=\GP^{Z_d}$ for $d\ge1$ by testing the single transcript
condition in $Z_d$, together with the reverse containment.
Thus $\mathcal E_d=Z_d$ by induction. The preceding reductions give
$\mathcal E_{k+1}$-completeness for $k$ specified cuts. In particular
\begin{equation}\label{eq:collapse}
             \hist\in\eqp\quad\Longleftrightarrow\quad
                      \CH=\eqp .
\end{equation}
Indeed membership at the level $Z_k$ proposed in~\cite[Conjecture 7.1]{BD}
would imply $Z_{k+1}=Z_k$ by completeness and
$Z_j\subseteq C_j\subseteq Z_{j+1}$. The second inclusion follows by
making one oracle query and using the complement of the answer as a gap.
The recursion for $\mathcal E_j$ then forces $Z_j=Z_k$ for all $j\ge k$,
and the sandwich forces $C_j=Z_k$ there. Conversely $\CH=Z_k$ implies
the proposed classification. This proves~\eqref{eq:collapse} at $k=1$.
The equivalence is compatible with the oracle separation for this
particular problem in \cite[Theorem~5.7(c)]{BD}.
At the class level, Beigel~\cite{Beigel} gives an oracle relative to
which $\mathsf P^{\mathsf{NP}}\not\subseteq\PP$. Since
$\mathsf P^{\mathsf{NP}}\subseteq Z_2$ relativizes, his result
also separates $Z_2$ from $\PP$ relative to an oracle.

\subsection{A short certificate for simultaneous isolation}\label{sec:isol}

Let $f(v)$ be a count of ordinary witnesses at a valid $b$-bit slot $v$.
A supplied list of polynomially many masks $S_j$ must isolate every
occupied label $a$ in at least one mask, meaning that exactly one valid
slot of label $a$ belongs to that mask. Validity is polynomial-time
decidable. Masks can be ordinary circuits, or circuits with gates for a fixed
$\PP$-complete language. Equivalently for the argument, one may use
a fixed uniform polynomial-time evaluator with such an oracle. Write $t_a$ for the size of the fibre and
$t_{aj}$ for its size inside $S_j$. The list works exactly when
\begin{equation}\label{eq:iso}
             \sum_a t_a\prod_j(1-t_{aj})^2=0 .
\end{equation}
The terms are nonnegative. Every occupied label needs a zero factor,
and an unoccupied label contributes zero. Sum over the whole syntactic
label range, including the largest possible count. Testing $f(v)=a$ lies
in $\PP$. Thus~\eqref{eq:iso} is a zero test on a gap relative to $\PP$,
so there is a deterministic reduction to one instance of $\hist$.
This is a consequence of the main proof. There is no need to supply an
additional certificate for verification of an already given list.

For existence, use random binary affine maps to $j$ bits, with masks their
zero fibres, as in the isolation method of Valiant and Vazirani~\cite{VV}.
For a nonempty set of $t$ slots take $j=1+\lceil\log t\rceil$.
The images of two distinct slots are independent and uniform, by the
independent affine equations. If $X$ counts hits, then
$\mu=t2^{-j}\in[1/4,1/2]$ and
\[
 \Pr(X=1)\ge\mathbb E[X-X(X-1)]\ge\mu-\mu^2\ge3/16 .
\]
Try all widths $1,\ldots,b+1$ independently and repeat the list $8(b+1)$
times. A union bound over at most $2^b$ fibres gives failure probability
at most $2^b(13/16)^{8(b+1)}<1$. A polynomial-length list therefore
exists. Appendix~\ref{app:choose} gives a deterministic construction with a
$C_2$ oracle and distinguishes its exact transcript from the masks alone. In particular a different problem in which evaluation
of the masks itself queries $\hist$ would require fresh analysis.

\section{Two further equality problems on circuits}\label{sec:rank}

Here are two independent reductions from equality for $k$ specified cuts.
They use only the combinatorics of the preceding tree interpretation. The
hardness level in their conclusion uses Theorem~\ref{th:main}.
Every probability in this section is on fair bits.

A tape is a Boolean function given by a circuit with an ordered list of
input bits. At a node in its prefix tree, $R_0$ consists of the remaining
height and the conditional mean. The rank $R_{s+1}$ is the law of the
sequence of $R_s$ labels along a uniformly chosen path from the node
to a leaf, including both endpoints. These are the ranks in
\cite[Section~3]{BD}. For a cut set the type is the iterated multiset of
conditional counts defined in Section~\ref{sec:heights}.

\begin{theorem}\label{th:rank}
For every fixed $k\ge1$ each of the following circuit problems is complete
for $Z_{k+1}=\mathcal E_{k+1}$ under deterministic polynomial-time many-one
reductions.
\begin{enumerate}
\item Equality of cut types for every set of at most $k$ cuts, with a
separate matching allowed for each set.
\item Equality of $R_k$. Hardness persists for balanced pairs with equal
$R_{k-1}$ and equal cut types for every set of at most $k$ cuts.
\end{enumerate}
\end{theorem}

The second assertion answers Problem~6 of Ben Daniel~\cite{BD}
affirmatively. Ben Daniel expected a negative answer at rank one
because the conditional means along a path reveal information about
each residual function. Section~\ref{sec:residualpaths} uses balanced
cells whose lower-rank path labels depend only on depth up to the
cell roots. The higher-rank law then records the coded multiplicities.
The upper bound is Proposition~3.7 of \cite{BD}. Indeed, expand the sum of squares of signed
multiplicities of entire paths of labels. On an ordered pair of paths
one can check equality of the two label sequences with polynomially
many queries to rank $k-1$ equality. At rank zero compare two ordinary
counts and the heights. This gives the stated upper bound inductively.
For cuts, conjoin polynomially many uniform tests by adding squares of
the corresponding gaps, using the inclusions between levels.

\subsection{Hiding all but the specified cut set}

The four-subtree transposition comes from~\cite[Lemma~7]{BDcomp}.
We need it to carry arbitrary multisets. Work with a family $F_i$ of
functions on $k+1$ blocks of common positive widths. The index ranges over all strings of its fixed bit width and is an
input to a single circuit. For the original pair use one index bit.
Construct $S_i$ and $k$ designated cuts preserving and reflecting equality
of the original types. Require all $S_i$ to agree whenever any designated
cut is missing, even if extra cuts are present.

For $k=0$ take $S_i=F_i$. Otherwise apply the construction once to the
joint family $F_j(x,\cdot)$ indexed by $y=(j,x)$, where $x$ is the first
block. Keep repeated occurrences. Denote the resulting tapes by $T_y$
and their common reference, the tape at the zero index, by $T_*$.
Read $j,x,u\mid v$ followed by a child tape. The bar is the first new cut
and all designated child cuts are retained. The bits $u,v$ select row
and column in
\[
  \begin{pmatrix}0&T_y\\ T_*&1\end{pmatrix}
\]
when $j=i$, or in its transpose otherwise. The constants ignore the
child tape. If the bar is missing, swap $u,v$ within their common block
wherever the orientations differ, preserving $j,x$. If a later
designated cut is missing, add the boundary before the child tape.
For each fixed $j,x,u,v$, the suffixes are either identical constants
or child tapes that agree under the inherited suffix cuts by induction.
The matchings for these fixed prefixes give equality at the finer cut
set, which implies equality at the original cuts.

At the designated cuts let $t_y,t_*,c_0,c_1$ be child types for $T_y,T_*$
and the two constants. They are integers or multiplicity vectors, hence
live in a torsion-free abelian group. Adjoining $v$ to the first child
block adds the two types in a row. Write $[z]$ for unit mass at $z$,
$\tau_c[z]=[z+c]$ and $\mu_i=\sum_x[t_{i,x}]$.
Relative to taking all matrices transposed, the change in the root
multiset of $S_i$ is
\[
       (\tau_{c_0}-\tau_{c_1})(\mu_i-2^{|x|}[t_*]).
\]
Since $c_0\ne c_1$, a finitely supported signed measure invariant under
translation by $c_1-c_0$ is zero. Thus equality of the new root types
is equivalent to equality of the original multisets, by induction.
Every other set of at most $k$ cuts omits at least one of the $k$
designated cuts and therefore gives equality. This also proves hardness
for exactly $k$ cuts.

\subsection{Hiding the internal paths of a residual}\label{sec:residualpaths}

Write $(U,V)$ for a binary choice and $[U,V,W,Z]$ for two successive
binary choices in the indicated order. With $\delta_z$ denoting a point
mass and $\otimes$ concatenation of paths, the defining recursion gives
\[
 R_s((U,V))=\delta_{R_{s-1}((U,V))}
           \otimes (R_s(U)+R_s(V))/2\qquad(s>0).
\]
Consequently the child ranks determine the parent rank. With one child
fixed, the other child's rank is recovered from the parent rank, by
projecting away the first coordinate and subtracting the fixed law.
Use averages of means at rank zero, with heights understood.

We use the selector pair from~\cite[Theorem~3.1]{BD}. For each $s\ge1$
and height $h\ge2s$ there are balanced $A_s,B_s$ with common $R_{s-1}$,
disjoint supports at $R_s$, and equal types under fewer than $s$ cuts.
Indeed, start with constant tapes of height $h-2s$ and iterate
\[
             P,Q\ \longmapsto\ [P,P,Q,Q],\quad [P,Q,P,Q].
\]
The first step gives equal means but disjoint paths of means, by the
label after the first bit. At each subsequent step the lower labels
above $P,Q$ agree, and the pooled law uses two copies of each.
At the next rank, the labels after the first bit differ because the
two pure child laws differ from their average after the common initial
label is removed. For cuts, if the cut after the first bit is absent,
swap the two bits. If present, fewer than $s-1$ cuts remain inside the
suffix, where the preceding pair agrees. One may add a cut at the
suffix boundary for this argument, since agreement under finer cuts
implies agreement under coarser cuts.

At level $s$ let $I=2^{|j|}$ be the family size for index $j$ and $\nu_i$ the probability
law of the source residual type after the first block. We will construct
paired tapes $P_i,N_i$. Equality of $R_s(P_i)$ is equivalent to equality
of the source types. The sum $R_s(P_i)+R_s(N_i)$ is independent of $i$,
using means at $s=0$. For $s>0$ the tapes are balanced and share
$R_{s-1}$. In fact, for $s>0$,
\begin{equation}\label{eq:tv}
 \operatorname{TV}(R_s(P_i),R_s(P_j))
       =\frac{1}{2I}\operatorname{TV}(\nu_i,\nu_j),
 \qquad \operatorname{TV}(\mu,\nu)=\tfrac12\|\mu-\nu\|_1 .
\end{equation}

At $s=0$ use the source and its complement, adjoining an ignored leading
bit if needed for height at least two. For $s>0$ recurse jointly on all
residuals indexed by $y=(j,x)$ as before. Call the child pair $U_y,V_y$.
Their height is at least $2s$. At this height take $A=A_s,B=B_s$.
Read $y$ and use the default or active cell
\[
       D_y=[U_y,A,V_y,A],\qquad E_y=[U_y,B,V_y,A].
\]
For $P_i$ activate just the indices with $j=i$. For $N_i$ activate the
others. Put
\[
        c_y=R_{s-1}((U_y,A)),\qquad e_y=R_{s-1}((V_y,A)).
\]
Replacing $A$ by $B$ leaves these codes unchanged. The code $c_y$
determines and is determined by the source residual type by cancellation
and induction. Moreover $c_y+e_y$ is constant over $y$. For $s=1$ use
the sum of means. For $s>1$ all $U_y,V_y$ have common $R_{s-2}$.
Thus the initial $R_{s-2}$ labels in the two codes agree throughout
the family. After that label, the sum is constant by the inductive
sum invariant. By the same recursion all cells share $R_{s-1}$ and are
balanced. For the latter claim the child means sum to one.

Every node down to the cell roots has an $R_{s-1}$ label depending only
on depth. Write $p$ for this common path including the cell root.
Relative to the all-default tape, the change in $R_s(P_i)$ is
\[
        \frac1{4I}\delta_p\otimes c_*\nu_i\otimes(R_s(B)-R_s(A)).
\]
Here $c_*$ renames residual types by their codes. Only paths entering
the second subtree change, and their preceding labels are fixed.
The sum of the changes for $P_i,N_i$ is the all-active change.
The last signed factor has norm two because the selector laws have
disjoint supports. The pushforward $c_*$ preserves the norm of the
difference because the code is injective on residual types. This proves
\eqref{eq:tv}. All source first blocks have the same width, so
$\nu_i=\nu_j$ exactly when the source residual multisets agree, with
their multiplicities. This gives both directions of the reduction.

Finally compare the $P_i$ under at most $s$ cuts. Refine the cut set
by including the boundary just before the data and selector subtrees.
If fewer than $s$ cuts lie strictly inside the suffix, fix the entire
prefix through this boundary. The two suffixes at that prefix are
identical or are the selectors $A,B$, which have equal types at those
suffix cuts. If all $s$ cuts lie inside the suffix, the new boundary
follows a single prefix block. Its multiset contains one copy each of
$U_y,V_y$ per $y$, together with $2^{|x|}$ copies of $B$ and
$(2I-1)2^{|x|}$ copies of $A$, for every $i$. Both cases give equality
at the finer cuts and hence at the original cuts.

For the size bound, let $q$ be the initial family index width and
$n=n_1+\cdots+n_{k+1}$ the number of source tape bits, with block
widths $n_1,\ldots,n_{k+1}$. On passing to the child at level
$t=1,\ldots,k$, its index has width $q_t=q+\sum_{a=1}^t n_a$.
The new prefix uses $q_t+2$ bits. The final block, including the
optional ignored bit, uses at most $n+1$ bits. Each output tape
therefore has at most $n+1+k(q+n+2)$ bits.

Use one indexed child circuit at each level. In the first reduction,
route the child index $y$ or the reference index zero to this circuit
and use a multiplexer for constant branches. In the second reduction,
pass $y$ and a bit selecting the positive or negative child, and
multiplex the data and selector outputs. A selector uses $O(k)$ gates because
at each pair of bits its current state chooses the first or the second
bit, and that bit selects the next state. At the base use one copy of
the source circuit of size $g$, with a possible output complement.
The tests and routing at level $t$ use indices of width at most
$q_t\le q+n$. Together with the selectors and multiplexers they add
$O(q+n+k)$ gates per level, giving $O(g+k(q+n+k))$ gates per output.
For an input pair $q=1$, so this is $O(g+k(n+k))$. Assembling the layers
takes polynomial time. This completes the proof of
Theorem~\ref{th:rank}.

\clearpage
\section{Extremal causal distance at equal rank}\label{sec:distance}

The ranks used here are the dyadic form of the iterated prediction
processes of Hoover and Keisler~\cite{HK}. With absolute cost on the
terminal Boolean payoff, the causal distance is the adapted
Wasserstein distance for the filtration that reveals the fair
bits in order~\cite{BBP,BDcomp}. Bartl, Beiglb\"ock and
Pammer~\cite[Theorem~4.11 and Proposition~7.2]{BBP} give the sharp
rank bound $N-1$ for general $N$-step filtered processes. The
corresponding threshold at dyadic height $h$ is $\lfloor h/2\rfloor$
by Ben Daniel~\cite[Theorem~3.1]{BD}. For the broader relation between
adapted topologies in finite discrete time see \cite{BBBE}.

We use Ben Daniel's address constructions
\cite[Theorem~3.5 and Problem~8]{BD}\cite[Theorem~2 and Lemma~4]{BDcomp}
to ask how much information equality at a fixed rank can lose.

A tape is a Boolean function on $N$ ordered independent fair bits.
At a node, $R_0$ records the remaining height and the conditional mean,
and $R_{s+1}$ records the law along a random path of the $R_s$ labels
from this node to a leaf, including both endpoints. Equality at a higher
rank implies equality at each lower rank by projection onto the initial
label. A causal matching chooses at every pair of pasts whether the two
next bits agree or are opposite. We may allow any joint kernel with
fair marginals. Each is a mixture of the two permutations. Sampling
a permutation for each pair of histories beforehand expresses the
resulting law as a mixture of deterministic matchings.

Write $d(F,G)$ for minimum disagreement and
$\rho(F,G)=1-2d(F,G)$ for maximum correlation of the signs
$f=(-1)^F,g=(-1)^G$. Let $\delta_r(N)$ be the largest distance
between two balanced tapes with equal $R_r$. Equivalently
$c_r(N)=1-2\delta_r(N)$ is the least such correlation. Logs are binary.
Ben Daniel~\cite[Corollary~1]{BDcomp} gives
$\delta_1(N)=\tfrac12-\Theta(1/N)$, with an upper bound
$\tfrac12-\tfrac1{128N}$. The theorem below determines the leading
deficit as $1/(2N)$ and gives lower-order terms.

\begin{theorem}\label{th:distance}
As $N\to\infty$,
\begin{align*}
 c_1(N)&=\frac1N+\frac{\log N}{N^2}+O(N^{-2}),\\
 c_r(N)&=\frac1N+\left(\frac{\ln2}{3}+o(1)\right)
                \frac{(\log N)^3}{N^2}
              &&(2\le r=o((\log N)^2)).
\end{align*}
More generally, if $2\le r\le N/(512\lceil\log N\rceil)$ then, uniformly for large $N$,
\[
 \frac1N+\Omega\!\left(\frac{r+(\log N)^3}{N^2}\right)
 \le c_r(N)
 \le \frac1N+O\!\left(\frac{r\log N+(\log N)^3}{N^2}\right)
 .
\]
In particular $\delta_r(N)=1/2-(1+o(1))/(2N)$ whenever
$1\le r=o(N/\log N)$. Section~\ref{sec:window} sharpens the lower bound to the order of the upper bound throughout this interval.
\end{theorem}

This would answer Problem~8 affirmatively. The existing tower has
$2a+(r-1)2^a a+2^a$ bits and distance $(1-2^{-a})^r/2$.
For fixed $r\ge2$ its bound on $c_r$ is $O(\log N/N)$.
An upper bound on distance from equal energy profiles gives
$c_r\ge1/(64N)$. Our bounds concern equality of path laws, which
is stronger than equality of energy profiles alone.

\subsection{A coupling from equal paths}\label{sec:paths}

Write $M_t$ and $L_t$ for the conditional means of $f,g$ after $t$
bits on their own tapes. Denote the increments by $A_t,B_t$.
The two possible increments at a given past are opposites with absolute
value at most one. Set $e_t=E A_t^2$ and $\ell_t=E|A_t|$.
For balanced tapes $\sum_t e_t=1$ by orthogonality.
Rank-one equality gives equality of the laws of the sign mean paths,
including the final signs.

More generally, let $V_t,V'_t$ be real vectors of norm at most one
formed from the respective prefixes through time $t$ with opposite
values at the two children of each past. Suppose the joint laws of each
vector path and the corresponding final sign agree. Take independent
fair tapes and multiply their density by
\[
           \prod_{t=1}^N(1+\langle V_t,V'_t\rangle).
\]
Each factor divided by four is a valid next-bit kernel by the norm and
opposite-value conditions, so the density integrates to one.
Expanding under the original independent law gives
\begin{equation}\label{eq:squares}
 \rho(F,G)\ge
 \sum_{S\subseteq [N]}\ \sum_{(j_t)_{t\in S}}
       \left(E\left[f\prod_{t\in S}V_{t,j_t}\right]\right)^2 .
\end{equation}
The inner sum independently chooses one vector coordinate for each
selected time. Equality of the path laws is used before the change of
measure.

Take $V_t=\operatorname{sgn} A_t$, with sign zero at zero.
By conditioning at times $t$ and $t-1$,
$E[f\operatorname{sgn} A_t]=E|A_t|$. The singleton terms give
\begin{equation}\label{eq:sign}
 \rho\ \ge\ \sum_t\ell_t^2,\qquad
 \ell_t^2\ge\max\{e_t^2,2^{1-t}e_t\}.
\end{equation}
The last bound uses nonnegativity of the magnitudes on the
$2^{t-1}$ equally likely pasts. In particular $\rho\ge1/N$.
If $2^s\le N-s$, let $x=\sum_{t\le s}e_t$. Then
\[
 \rho\ge 2^{1-s}x+(1-x)^2/(N-s)\ge1/(N-s).
\]
Taking $s=\lfloor\log N\rfloor-1$ suffices for the stated lower
bound on $c_1$.

For $1\le r\le N-1$ we also have $c_r\ge1/(N-r+1)$.
Projecting $R_r$ onto the label at depth one gives the unordered
pair of ranks $r-1$ of its children. Thus we can match the first
$r-1$ steps leaving equal rank one at every matched pair.
The remaining $n=N-r+1$ steps start at a common mean $z$.
Retaining the empty set and singletons in~\eqref{eq:squares}
gives conditional correlation at least
$z^2+(1-z^2)^2/n\ge1/n$ since $n\ge2$.
Average over the matched prefixes.

\subsection{Rank one at arbitrary lengths}\label{sec:cal}

A useful balanced tape reads a single output bit at a predictable
time $T$, meaning that $\{T=i\}$ is known before bit $i$. Its sign
martingale stays zero until that bit and then stays at its output
sign. Indeed every future summand $\ind{T=i}(-1)^{X_i}$ has zero
conditional expectation before time $i$. Equal laws of $T$ therefore
give equal rank one. On unequal read times the later sign has mean
zero given the past just before it. Hence correlation is at most the
probability of equal times under any causal matching.

Take $m=\lceil\log N\rceil$, $K=N-m$, and let $S=2^a$ be the
largest power of two at most $K/2$. Write $B=K-S$. We use the
first $S$ and last $B$ of times $m+1,\ldots,N$ as two groups.
We only need $N$ large enough that $8m<m+S+1$.
Choose the first group provisionally with probability
$p=2^{-m}\lfloor 2^m S/K\rfloor$. On the first tape read an
$m$-bit word most significant bit first at odd times
$1,3,\ldots,2m-1$. Select the first group if this word represents
an integer below $2^mp$. Stop as soon as the comparison is
decided, or at digit $m$, and call that digit $\tau$. The second
tape uses the same rule with the even times $2,4,\ldots,2m$.
These two streams of selector bits are independent under every causal
matching, because the next required bit is always fair given the entire
joint past. On either tape $E\tau\le2$, by the probability of agreeing
with each initial segment of the threshold.

On a provisional first choice read the $a$ bits immediately following
the last selector bit on that tape as an index $j\in\{1,\ldots,S\}$.
Use time $m+j$ unless $m+j\le 2\tau+a$, in which case switch to
the second group. Both tapes use this same conservative cutoff. The
probability of a switch on either particular tape is at most
$2E\tau/S=O(1/K)$ since $a\le m$ and the index is fresh on that tape.
All second-group choices are known by time $3m$. For that group take
a $2m$-bit integer $U$, at times $4m+1,\ldots,6m$ on the first tape,
$6m+1,\ldots,8m$ on the second. Use position
$1+\lfloor BU/2^{2m}\rfloor$ in the second group.
The read times are predictable and have identical one-tape laws.

Given two provisional first choices, condition only through the later
comparison stop. The index windows start at different times by parity.
Every bit of the later window must equal an already known bit for
the indices to agree. Each requirement costs probability $1/2$ even
when the windows overlap. Before the cutoff, equality therefore costs
$1/S$. Discarding switched paths cannot add a first-group collision.
Both actual second choices occur with probability at most
$(1-p)^2+O(1/K)$. Their fresh words are independent conditionally
on the earlier choices as they occupy disjoint intervals. Each output
index has probability at most $1/B+2^{-2m}$. We obtain
\[
 \rho\le p^2/S+\big((1-p)^2+O(1/K)\big)(1/B+2^{-2m})
       =1/K+O(K^{-2})
\]
since the excess of $p^2/S+(1-p)^2/B$ over $1/K$ is
$(1/S+1/B)(p-S/K)^2$. This proves the rank-one asymptotic.

\subsection{The cost of predicting the time of a jump}\label{sec:entropy}

Rank two supplies more than the path of a sign martingale. At every
time it supplies the conditional law of its future path. We use a
single forecast to quantify the extra correlation this forces.

Let $l=\log N$. We show that for equal rank two and $N$ large,
\begin{equation}\label{eq:entropy}
   \rho\ge\frac1N+
    \frac{(\ln 2)\,l^3/3-O(l^2\log l)}{N^2}.
\end{equation}
We may assume $\rho<1/N+l^3/N^2$. Otherwise the assertion already holds.
From~\eqref{eq:sign}, with $D=\sum_i(\ell_i-e_i)$, we have
\[
  (1+D)^2/N\le\rho,\qquad
  D\le l^3/(2N),\qquad \sum_i(e_i-1/N)^2\le l^3/N^2.
\]
Let $I$ be the integer interval $[\lceil l^3\rceil,\lfloor N/2\rfloor]$.
For $i\in I$ put $L_i^*=\log(N/i)$ and $w_i=L_i^*/i$, taking both
to be zero elsewhere. Use the forecast
\[
 X=\sum_i w_i A_i^2,\quad P_t=E[X\mid\mathcal F_t],\quad
 \mu=EX,\quad \Delta P_t=P_t-P_{t-1},
\]
where $\mathcal F_t$ is the prefix information on the first tape.
The rank-one labels through time $t$ recover the past squared
increments, and the current label gives the law of future increments.
Thus $P_t$ is determined by these labels. Rank-two equality gives the
same joint path law for the forecasts, sign means and terminal signs on
both tapes.

Use~\eqref{eq:squares} with
\[
 V_t=(A_t,H_t),\qquad
 H_t=(1-A_t^2)\operatorname{sgn}(\Delta P_t).
\]
Both coordinates have opposite child values. The squared norm is at
most $A_t^2+(1-A_t^2)^2\le1$. Keep the singleton first-coordinate terms
and the terms with $H_t$ and $A_i$ at two times $t<i$. We get
\begin{equation}\label{eq:cross}
 \rho\ge\sum_i e_i^2+\sum_{t<i}\big(E[H_t A_i^2]\big)^2,
\end{equation}
since $E[f A_i]=e_i$ and $E[fH_tA_i]=E[H_t A_i^2]$ by conditioning
on the prefixes at $i$ and $i-1$.

Set $S=\sum_t E[(1-A_t^2)|\Delta P_t|]$. As $A_i^2$ is predictable,
$E[H_t A_i^2]=0$ for $i\le t$. Therefore
\[
 S=\sum_t E[H_t X]=\sum_{t<i}w_i E[H_t A_i^2],
 \qquad
 \rho\ge\frac1N+\frac{S^2}{\sum_i (i-1)w_i^2}.
\]
Here we used Cauchy's inequality on the full array of pairs.

Put $\phi(x)=x\log x$ for $x>0$ with $\phi(0)=0$.
If a nonnegative martingale moves from $x$ to $x\pm a$, $0\le a\le x$,
its expected increase in $\phi$ is convex in $a$, zero at $0$ and $x$
at $a=x$. It is at most $a$. Telescoping and superadditivity of $\phi$
give
\[
 \sum_t E|\Delta P_t|\ge E\phi(X)-\phi(\mu)
 \ge \sum_{i\in I}e_i w_i\log(w_i/\mu)
          -\frac{2}{\ln 2}\,w_{\max} D ,
\]
using $-\phi(u^2)\le(2/\ln 2)u(1-u)$ on $[0,1]$.
To pass to $S$, the part of $X$ through time $t$ is already known
at $t-1$. The remaining conditional mean at $t-1$ is at most
$w_{\max}(1-M_{t-1}^2-A_t^2)$ by conditional orthogonality. Its
two updated values are nonnegative, so the change in either direction
is bounded by this mean. Thus
\[
   \sum_t E[A_t^2|\Delta P_t|]\le 2w_{\max}D
\]
by $u^2(1-u^2)\le2u(1-u)$.

Finally put
\[
  H=\sum_{i\in I}(L_i^*)^2/i
   =(\ln2)\,l^3/3+O(l^2\log l),
\]
by integrating the decreasing function $(\log(N/x))^2/x$.
We have $w_{\max}\le l^{-2}$, $\sum w_i=O(l^2)$ and
$\|w\|_2=O(l^{-1/2})$ by summing $l^2/i^2$ from $l^3$.
Thus $\mu=O(l^2/N)$ by Cauchy and the bound on $e_i-1/N$.
Also $\mu>0$ for large $N$, since zero energies throughout $I$
would violate that bound. On $I$ we get
$\log(w_i/\mu)\ge L_i^*-O(\log l)$.
The vector $(w_i L_i^*)_i$ has norm $O(l^{1/2})$, giving
\[
 \sum_i e_i w_i L_i^*=H/N+O(l^2/N),\qquad
 S\ge (H-O(l^2\log l))/N .
\]
As $\sum_i(i-1)w_i^2\le H$, this proves~\eqref{eq:entropy}.
Together with $1/(N-r+1)$ it proves the claimed lower bound on $c_r$.

The forecast step would fail at rank one. On four bits read bit 3 or
4 according to bit 1 on one tape and bit 2 on the other. The laws
of the jump time agree and the optimal correlation is $1/2$.
Taking just $w_3=1$ on the first tape gives $S=1/2$ and denominator
two. Keeping $\sum_i e_i^2=1/2$ in~\eqref{eq:cross} would give
the false lower bound $5/8$. The forecast jumps at different times.

\subsection{Coded transitions}\label{sec:codes}

We next construct two tapes with equal rank $r\ge2$ for which even an
optimal causal matching has little correlation. We replace the disjoint
tables in the address tower of~\cite{BD} by codes. To control the
second-order term, a position passed over as a possible output may
also serve as a control bit for a future group of positions.

\paragraph{Raising the rank.}
For a terminal colour in any finite set, use its conditional law at rank
zero together with the remaining height, and the same path recursion.
Suppose one appends a common family of suffixes indexed by the colour
and all of these suffixes have the same rank $b$. Equality at rank $s$
of the old colour tapes then gives equality at rank $s+b+1$ after
substitution. Here is the argument, extending the address lifting in
\cite[Lemma~4]{BDcomp}. In the old part, new labels of rank
at most $b$ are constant at each depth by backward induction.
The new rank $b+1$ at any such prefix is determined by the old
conditional colour law and the fresh suffix. Inductively, to get
rank $b+s+1$ for $s>0$, take the path of old rank-$(s-1)$ labels.
Each entry determines the corresponding new rank-$(b+s)$ label
up to the boundary. Its last entry determines the terminal colour.
An independent fresh suffix then supplies the rest of the path in
law. This construction is the same at every old prefix of fixed
depth. It proves the assertion. This argument concerns one-tape
laws, so no independence between coupled tapes is assumed.

\paragraph{Random words from a short interval.}
Use $m=\lceil\log N\rceil$, $h=6m$, $A=2^h$ and colours the
$h$-bit words. Given a codeword of length $h$ over $q$ symbols, read
one bit from each of $h$ consecutive segments of $q$ fresh bits at
the position given by its symbol. This gives a uniform new colour
whatever the old input. For two inputs whose codewords have $D$
agreements, condition on the joint past before the interval.
A specified pair of new words has probability at most $2^D/A^2$.
Indeed a segment with different positions supplies independent bits
since the later bit is fair given the entire past. At equal positions
each specified pair has probability at most $1/2$. Multiply these
conditional bounds. The probability of identical words is at most
$2^{D-h}$.

Use two elementary code constructions.
\begin{enumerate}
\item On 16 symbols use $A$ words of distance at least $h/2$.
A greedy packing works since one choice excludes fewer than
$2^h16^{h/2}=16^h/A$ words. Even enumerating all $16^h$
words costs polynomial time in $N$.
\item For $q$ a power of two at least $h$, split the input into
field coefficients of $\log q$ bits, starting with the constant term,
padding only the last coefficient. Evaluate this polynomial of degree
at most $d=\lceil h/\log q\rceil-1$ at $h$ distinct elements of
$\mathbb F_q$. This is a Reed--Solomon evaluation. Distinct inputs
agree in at most $d\le h/2$ positions. For uniform independent inputs
$c,c'$ let $D_q$ be the number of agreements and $W_q=2^{D_q}-1$.
For $z=2,4$,
\begin{equation}\label{eq:code}
 E_0[\ind{c\ne c'}(z^{D_q}-1)]
 \le\sum_{j=1}^d\binom hj (z-1)^j q^{-j}
 \le \exp((z-1)h/q)-1 .
\end{equation}
Indeed expand over nonempty subsets of agreeing coordinates.
No subset of size above $d$ contributes off the diagonal.
At any $j\le d$ specified positions, before excluding the diagonal,
the probability of agreement is $q^{-j}$ by interpolation, since
the low $j$ coefficients are uniform even given the others.
Thus both first and second moments of $W_q$ off the diagonal are
$O(h/q)$. All field sizes here are polynomial in $N$.
One can construct the fields by testing monic binary polynomials
for irreducibility by trial division in time polynomial in $q$.
\end{enumerate}

\paragraph{Keeping two colours nearly independent.}
As initial colours take the first $h$ bits on one tape and the
second $h$ bits on the other, reserving $2h$ bits on each.
Their laws agree at rank zero and they are independent under every
causal matching. Apply $r-2$ common updates. Use the first code
for the initial $t_*=r-2-s_*$ updates, with
$s_*=\min(r-2,2+\lceil h/\log h\rceil)$. For the remaining $s_*$
updates use the evaluation code at the least power of two $q\ge8h$,
increasing this threshold to $8h\lceil\log h\rceil$ on the very last
evaluation update, if any. By rank lifting with $b=0$ the two colour
tapes now agree at rank $r-2$.

For analysis only, discard a history as soon as the two colours agree
at a boundary. By the distance estimates the discarded probability is
at most
\[
        A^{-1}+(r-2)2^{-h/2}=O(N^{-2}).
\]
At evaluation steps track an upper bound $C/A^2$ on the unconditioned
surviving mass at a specific colour pair. At the next pair, before
discarding the diagonal, the mass is at most
\[
 A^{-2}\big(1+C E_0[\ind{c\ne c'} W_q]\big)
 \le A^{-2}(1+C/4),
\]
since $\exp(1/8)-1<1/4$. The constant part of $1+W_q$ is integrated
against total mass at most one. If the short first-code updates were
absent, start with $C=1$. Otherwise the first evaluation update alone
gives $C\le2^{h/\log h}$ since distinct inputs have at most
$h/\log h$ agreements. There are then $\lceil h/\log h\rceil$
ordinary evaluation updates still available before the last one.
Contraction gives a bounded $C$ in either case. By~\eqref{eq:code}
the last update gives $C=1+O(1/\log h)$. With no updates independence
already suffices. The resulting subprobability $\nu$ on the distinct
pairs is dominated by $1+o(1)$ times the independent uniform law.
This estimate holds under every causal matching.

The prefix length $P$ satisfies
\[
 P\le2h+16hr+O(h^3/\log h+h^2\log h)
      \le96rm+o(m^3).
\]
Use a further $L=\lceil m^{5/2}\rceil$ control positions, then
$K=N-P-L$ potential data positions. Thus $K\ge N/2$ for the
stated range and large $N$.

\subsection{Scheduling the read decisions and their addresses}\label{sec:skip}

Fix $0<\eta<1/4$, $0<\varepsilon<\eta/8$. Constants in error bounds
may depend on them. Split the $K$ consecutive positions into groups.
Let $T_j$ count positions in the tail before group $j$, including
the initial $L$ positions, so $T_0=L$. Use the largest power of two
$B_j\le\eta T_j$ as group size and put $T_{j+1}=T_j+B_j$, as long
as the total assigned through this group stays at most $K/2$.
Put all remaining positions in a last group $s$. Thus $T_s=\Theta(K)$,
$B_s\ge K/2$, $s=O(\log N)$ and $T_{j+1}/T_j>1+\eta/2$
before the last group. Write $R_j^*=K+L-T_j$ for the remaining size.

Use a separate schedule for each colour, identical on both tapes
when they have that colour. The following random choices select
fixed positions, independently for distinct colours. They are made
before either tape is sampled.
\begin{enumerate}
\item Reserve the last $W_j=\lfloor\varepsilon T_j\rfloor$ of the
$T_j$ positions as the address window for group $j$. Even its start
is after all earlier groups' control and address requests, because
$T_j-W_j>T_{j-1}$ for $j>0$.
For $j<s$ draw $2m$ control positions successively and uniformly without
replacement among the first $T_j-W_j$ positions, excluding every
earlier requested position on this schedule. Their significance in the
decision word follows the draw order. Do not sort them by time.
All the positions are known by the decision deadline. There are enough because
only $O(m^2)=o(L)$ positions are requested in all. Use the resulting
word to decide whether to read in group $j$ if still waiting.
It succeeds when its integer value is below
$\lfloor 2^{2m}B_j/R_j^*\rfloor$. The last decision always succeeds.
\item For $j<s$ use $b_j=\log B_j$ bits in the window, in time
order, to address one of $B_j$ positions. To place them choose
a uniform shift from $0,\ldots,\lfloor W_j/2\rfloor$. After this
shift use $b_j$ consecutive disjoint intervals each of length
$\lfloor W_j/(2b_j)\rfloor$, sampling one independent uniform
position per interval. In the last window use $2m$ positions chosen
uniformly without replacement and map the integer $U$ to position
$1+\lfloor B_s U/2^{2m}\rfloor$.
\end{enumerate}
Output the bit at the addressed position in the first successful group.
All candidate reads are predictable. Data bits skipped by a tape
may be used later as controls. For each fixed schedule the control
and address sets are disjoint and the words individually uniform
and independent on that tape. Thus the read-time law is the same at
every colour, and the balanced tails share rank one. Applying rank
lifting with $b=1$ gives equal rank $r$ for the final functions.

For one tape let $\theta_j$ be the success probability of decision $j$,
$a_j=\prod_{k<j}(1-\theta_k)$, $p_j=a_j\theta_j$, and let $\beta_j$
be the probability that two independent addresses of group $j$ coincide.
Thus $\beta_j=1/B_j$ except for the last group, where
$\beta_s\le1/B_s+B_s2^{-4m}$. With $j<s$ we have
$\theta_j=B_j/R_j^*+O(2^{-2m})$. Comparing the products with the
telescoping products for $B_j/R_j^*$ gives
$|p_j-B_j/K|\le(s+1)2^{-2m}$ also at the last group.
Since the $p_j$ sum to one,
\begin{equation}\label{eq:baseline}
 \sum_j p_j^2\beta_j
 \le 1/K+\sum_j(p_j-B_j/K)^2/B_j+B_s2^{-4m}
 =1/K+o(N^{-2}).
\end{equation}

\subsection{The cost of coincident control bits}\label{sec:matching}

The matching may depend on the complete fixed schedules. We first bound
its success for \emph{each} pair of schedules by quantities depending
only on those schedules. We then average these majorants, rather than
assuming that random schedules are hidden from the matcher.

\paragraph{Ordered addresses.}
Fix distinct colours and the joint past before address window $j<s$.
The two first-success events at $j$ are already determined.
Write the two ordered lists of address positions as
$x_1<\cdots<x_b$, $y_1<\cdots<y_b$ with $b=b_j$.
Let $D_j$ count indices with $x_i=y_i$.
The probability that the addresses match is at most
$\beta_j 2^{D_j}$. Indeed each index with unequal times requires
a fresh fair bit to equal a known bit at time $\max(x_i,y_i)$.
These maxima strictly increase with $i$. We drop the constraints
at equal times. This explains why a shared position at \emph{different}
indices incurs no extra factor here.

Under the schedule distribution fix the first address list and
condition on the second shift. Coincidences at the same index are
then independent with probabilities $p_i'\le1/\lfloor W_j/(2b)\rfloor$.
Their sum is uniformly $O(b^2/W_j)=o(1)$.
Averaging over the shift, each position has probability at most $2/W_j$
of equalling any fixed position. Thus
\[
 E_{\rm sched}(2^{D_j}-1)=
 E_{\rm shift}\left[\prod_i(1+p_i')-1\right]
 \le(1+o(1))2b/W_j=O(m/T_j).
\]
For the last address take $D_s$ to count \emph{all} common times.
Here use the general bound below to get probability at most
$\beta_s2^{D_s}$ with $E_{\rm sched}(2^{D_s}-1)=O(m^2/T_s)$.

\paragraph{General overlaps.}
For two fixed collections of requested bits with $D$ common times,
the probability of any event on their words differs from its probability
$p$ under independent tapes by at most $p(2^D-1)$. For any prescribed
word pair each time with a constraint costs at least a factor two
in probability, so the upper bound follows by summing atoms.
When $D=0$ these bits are independent. When $D>0$ the lower estimate
follows from nonnegativity. For the last address bound just used,
expose one list and then draw the other without replacement.
Expanding $2^{D_s}$ over subsets of matched positions gives a bound
$\exp((2m)^2/(W_s-2m))$ for its expectation.

For fixed requests of $n_k,n'_\lambda\le2m$ decision bits in the
respective groups of two distinct colours, the schedule overlap satisfies
\begin{equation}\label{eq:overlap}
 E_{\rm sched}(2^D-1)
 \le \frac{1+o(1)}{1-\varepsilon}
        \sum_{k,\lambda}\frac{n_kn'_\lambda}{T_{\max(k,\lambda)}}.
\end{equation}
To see this expand over nonempty subsets of matched pairs of bits.
Only matchings can contribute since a schedule never reuses a
requested position. Expose both schedules in group order, breaking
ties consistently, and in draw order within each group. On exposing the later endpoint of a prescribed
pair in group $j$, the chance of hitting the prescribed position is
at most $1/((1-\varepsilon)T_j-O(m^2))$, including the exclusion
of earlier addresses. Let $c_e$ be this bound for edge $e$ and
$S=\sum_e c_e$ over all pairs of requested slots. Multiplying
conditional bounds at successive exposures bounds the probability
of every prescribed matching by the product of its $c_e$.
Summing over all nonempty edge sets gives
\[
  E_{\rm sched}(2^D-1)\le\prod_e(1+c_e)-1\le\ee^S-1 .
\]
Geometric growth gives $S=O(m^2\sum_j(2j+1)/T_j)=O(m^2/L)=o(1)$
uniformly over the requested slots. Using $\ee^S-1=S(1+O(S))$
and grouping the edges by the two group indices proves~\eqref{eq:overlap}.

\paragraph{First successful groups.}
Let $E_j,E'_j$ be the individual decision successes, defined even
when a previous decision has already succeeded. Expand
\[
  \ind{E_j}\ind{E'_j}
      \prod_{k<j}(1-\ind{E_k})\prod_{k<j}(1-\ind{E'_k}).
\]
For each selected earlier success request all its $2m$ bits.
For a success at $j<s$ split the event of lying below the threshold
into disjoint binary prefixes according to the first strictly smaller
digit. At most one prefix has each length $t$, of probability $2^{-t}$.
Conditional on success, its mean length $\lambda_j$ satisfies
\[
 \lambda_j\le\log(1/\theta_j)+O(1)
              \le\log(K/T_j)+O_\eta(1).
\]
Indeed, beyond $\lceil\log(1/\theta_j)\rceil+u$ the conditional tail
is at most $2^{-u}$. Also $\theta_j\ge B_j/(2K)$ for large $N$.
At $j=s$ use the empty prefix and $\lambda_s=0$.

For fixed schedules make a nonnegative error bound $\Psi_j$ by
summing, over the expanded terms and prefix pairs, their independent
probabilities times $2^D-1$ with $D$ counting the corresponding
decision overlaps. Under independent tapes the alternating sum is
$p_j^2$, so the general overlap bound gives probability at most
$p_j^2+\Psi_j$ under any causal matching.

Write $w=2m$ and $\alpha_k=\theta_k/(1+\theta_k)$ for $k<j$.
The sum of absolute independent weights is $\theta_j^2 Z_j$ with
$Z_j=\prod_{k<j}(1+\theta_k)^2=1+O(T_j/K)$, since
$\sum_{k<j}\theta_k\le 2T_j/K$. Upon normalization the earlier
success indices on either side are included independently with
probability $\alpha_k$, each requesting all $w$ bits. The two
target prefix lengths are independent with mean $\lambda_j$.
These are weights of the expansion. Applying~\eqref{eq:overlap}
to every term and then averaging those weights gives
\begin{align*}
 E_{\rm sched}\Psi_j
 \le \frac{1+o(1)}{1-\varepsilon}\theta_j^2Z_j
 \left(
 \frac{\lambda_j^2}{T_j}
 +\frac{2w\lambda_j}{T_j}\sum_{k<j}\alpha_k
 +w^2\sum_{k,\ell<j}\frac{\alpha_k\alpha_\ell}{T_{\max(k,\ell)}}
 \right).
\end{align*}
The middle term includes both directions of overlap between the
target and an earlier decision. The last term includes all ordered
pairs of earlier groups. In particular,
\[
 \frac{\sum_{k<j}\alpha_k}{T_j}\le\frac{2}{K},\qquad
 \sum_{k,\ell<j}\frac{\alpha_k\alpha_\ell}{T_{\max(k,\ell)}}
 \le 2\sum_{\ell<j}\frac{\alpha_\ell}{T_\ell}
                       \sum_{k\le\ell}\alpha_k
 =O(1/K).
\]
The stopping rule in Section~\ref{sec:skip} gives $T_j-L\le K/2$
for every $j\le s$. For $k<s$ this gives
$\theta_k\le B_k/R_k^*\le2B_k/K$. Hence
$\sum_{\ell<j}\alpha_\ell\le2(T_j-L)/K\le1$ and
$\sum_{k\le\ell}\alpha_k\le2T_{\ell+1}/K\le2(1+\eta)T_\ell/K$.
Thus both earlier-index terms are $O(m^2/K)$ since
$\lambda_j\le w$. The factor $Z_j-1=O(T_j/K)$ adds at most
$O(m^2/K)$ to the leading term after factoring out $\theta_j^2$.
Consequently
\[
 E_{\rm sched}\Psi_j\le\theta_j^2\left(
       \frac{1+o(1)}{1-\varepsilon}\frac{\lambda_j^2}{T_j}
                                    +O(m^2/K)\right).
\]

\paragraph{Summation and order of choices.}
For each pair of distinct colours, the probability of a collision
in group $j$ is at most
$\beta_j 2^{D_j}(p_j^2+\Psi_j)$ under every matching conditionally
on the joint history through the colour prefix of length $P$.
Put $h_j=2^{D_j}-1$ and denote schedule means by bars.
All controls for decisions through $j$ are at positions at most
$T_j-W_j$, and both address lists for $j$ lie in $(T_j-W_j,T_j]$.
Each list is drawn with fresh randomness. Thus the decision and address
requests use disjoint times, and $h_j$ and $\Psi_j$ are independent
under the schedule distribution.
The mean excess in this bound over $\beta_jp_j^2$ is
\[
  \beta_j\big(p_j^2\bar h_j+\bar\Psi_j+\bar h_j\bar\Psi_j\big).
\]
The address bounds give $\bar h_j=O(m/T_j)$ for $j<s$ and
$\bar h_s=O(m^2/T_s)$, where $T_s=\Theta(K)$. Thus $\bar h_j=o(1)$
uniformly and the product term changes the coefficient of $\bar\Psi_j$
by a factor $1+o(1)$. Since $p_j\le\theta_j$, the mean excess is at most
\[
 \beta_j\theta_j^2
 \left(\frac{1+o(1)}{1-\varepsilon}\frac{\lambda_j^2}{T_j}
                 +O(m/T_j+m^2/K)\right).
\]
Sum the excesses over groups and all ordered distinct colour pairs,
giving each pair weight $A^{-2}$. Some fixed choice of schedules
achieves at most the resulting expectation. Fix it now. Under any
matching, charge the baseline~\eqref{eq:baseline} once against total
mass at most one. For the excesses use the surviving pair bound
$(1+o(1))/A^2$ proved above. Restore $O(N^{-2})$ for discarded histories.

At $j<s$ we have $\beta_j\theta_j^2\le
(B_j/K^2)(1+O(T_j/K))$ since $R_j^*\ge K/2$.
The additive remainders, including the last window, cost
$O_{\eta,\varepsilon}(m^2/K^2)$ in total, using $\sum B_j/T_j=O(m)$.
The relative errors, including the density bound for the colour pair,
remain on the leading sum. Thus the correlation is at most
\[
 \frac1K+\frac{1+o(1)}{(1-\varepsilon)K^2}
       \sum_{j<s}\frac{B_j}{T_j}\lambda_j^2
       +O_{\eta,\varepsilon}(m^2/K^2).
\]
It remains to bound
\[
  \sum_{j<s}\frac{B_j}{T_j}\lambda_j^2
  \le \frac{\eta}{\ln(1+\eta)}
       \int_L^{T_s}(\log(K/x))^2\,\frac{dx}{x}+O_\eta(m^2)
  \le \frac{\eta}{\ln(1+\eta)}\,\frac{\ln2}{3}(\log K)^3+O_\eta(m^2).
\]
Indeed $B_j/T_j\le\eta\,\ln(T_{j+1}/T_j)/\ln(1+\eta)$.
The binary logarithm changes by $O_\eta(1)$ on each interval, so
replacing the square of its left endpoint value by the integrand
costs $O_\eta(m)$ there before summing.

This proves the upper order in Theorem~\ref{th:distance} since
$K\ge N/2$ and $N-K\le96rm+o(m^3)$.
If $r=o(m^2)$ also $1/K=1/N+o(m^3/N^2)$.
The upper limit of $(c_r-1/N)N^2/(\log N)^3$ is therefore at most
\[
 \frac{\eta}{(1-\varepsilon)\ln(1+\eta)}\,\frac{\ln2}{3}.
\]
Take $\varepsilon=\eta/16$ and then let $\eta$ decrease to zero.
With~\eqref{eq:entropy} this proves the matching constant.
The fixed schedules give polynomial-size descriptions, since $A$
is polynomial in $N$. The next proposition gives a uniform constructor.

\subsection{An effective choice of all the positions}\label{sec:effective}

\begin{proposition}\label{pr:effective}
In the range $2\le r\le N/(512\lceil\log N\rceil)$ the upper
bounds on $c_r$ above, including the coefficient for $r=o((\log N)^2)$,
are attained asymptotically by pairs of circuits constructible
deterministically in time polynomial in $N$.
\end{proposition}

\begin{proof}
A direct conditional expectation of the cost of the best causal matching
would require an optimization over paths. We instead choose positions
by a rational upper bound valid for every matching. It is important
to keep the independent cost separate.

Use $J=\lceil\log m\rceil$, $\eta=1/J$ and
$\varepsilon=1/(16J)$ for sufficiently large $N$. Put $F_j=T_j-W_j$,
$U=4m(s+1)$, $g_j=\beta_jp_j^2$. The final address uses $2m$ disjoint
bins of size $\lfloor W_s/(2m)\rfloor$, one position per bin, then
the same rounding map as before. Other addresses still use shifted
intervals. Each schedule excludes all of its previous control and
address positions when placing a decision. We process groups in order.
Within a group we put down \emph{all} decisions before any addresses.

\paragraph{A computable bound.}
For two distinct colours and target group $j$ take the set
$\mathcal E_j$ of all pairs of decision slots, one from either colour,
in groups through $j$. Allow the two groups to differ. For each
slot $u$ let $f_j(u)$ be the fraction of independent absolute weight
of the one-tape expansion requesting it. In group $k<j$ this is
$\theta_k/(1+\theta_k)$. In group $j<s$ at significance position
$l$ it is the sum of $2^{-t}/\theta_j$ over the accepted prefix
lengths $t\ge l$. There are no decision slots in group $s$.
For edge values $x_e$ set
\[
 V_j(x)=\beta_j\theta_j^2 Z_j
   \sum_{e=(u,v)\in\mathcal E_j} f_j(u)f_j(v)x_e
     \prod_{d\in\mathcal E_j\setminus\{e\}}(1+x_d).
\]
When each $x_e$ is the indicator of equal positions, $V_j(x)$ bounds
$\beta_j\Psi_j$. Indeed, if $t\ge1$ requested edges coincide, marking
one of them and allowing arbitrary other coincidences costs at least
$t2^{t-1}\ge2^t-1$. The normalized weight requesting both endpoints
of an edge is $f_j(u)f_j(v)$. Hence the following quantity bounds the excess over
$\sum_j g_j$ for this pair when $h_j=2^{D_j}-1$,
\[
          \sum_j\big(g_j h_j+(1+h_j)V_j(x)\big).
\]
Sum these potentials over distinct pairs. We avoid expanding either
the products or the exponentially many survival terms.

\paragraph{Decisions.}
For an edge joining groups $k,l$ use the initial value
$x_e^0=1/(F_{\max(k,l)}-U)$. Replace it by its indicator when both
slots are assigned. Expose one slot at a time. Under a uniform choice
of an available position any newly resolved edge has hit probability
at most its initial value. Within one pair all newly resolved edges
share an endpoint and at most one can hit, since the opposite slots
are at distinct positions. Each monomial in $V_j$ is multilinear and
nonnegative, so its average cannot increase. This holds for every
target $j$, including later groups. Select a position minimizing
the resulting total potential.

\paragraph{Addresses.}
Start $h_j$ at the following upper bound on the mean excess against
\emph{any fixed} address of the other colour,
\[
 \rho_j=
 \begin{cases}
 (2b_j/W_j)(1+1/q_j)^{b_j},&j<s,\quad q_j=\lfloor W_j/(2b_j)\rfloor,\\
 (1+1/q_s)^{2m}-1,&j=s,\quad q_s=\lfloor W_s/(2m)\rfloor .
 \end{cases}
\]
For $j<s$ use the ordered-address proof, bounding
$\prod(1+p_i')-1$ by $(1+1/q_j)^{b_j}\sum p_i'$ before averaging
the shift. In the last window all intersections are in corresponding
bins. Assign addresses one colour at a time, replacing $h_j$ by
$2^{D_j}-1$ as each pair becomes determined. The coefficients
$g_j+V_j(x)$ against already assigned addresses of the current
group are fixed. To attain a weighted sum no larger than its mean,
choose a minimizing shift and then a minimizing position in each
interval in order. Conditional on the shift the expected factor
$2^{D_j}$ against one fixed list is a product. Use two or one for
a resolved match or miss and $1+1/q_j$ or one according as the
opposing ordinal is or is not in an unresolved interval. For the last
address omit the shift. No future term changes at this step.

\paragraph{Size and loss.}
Here $s=O(mJ)$ and $U=O(m^2J)=o(L)$. The total initial edge
weight in each $V_j$ is
\[
 O\left(m^2\sum_{k=0}^{s}(2k+1)/T_k\right)
       =O(m^2 J^2/L)=o(1),
\]
using geometric growth by $1+1/(2J)$. Consequently every product in
$V_j(x^0)$ is $1+o(1)$ and each $x_e^0$ is
$(1+o(1))/T_{\max(k,l)}$. Summing the marked edge gives the same
two target and earlier-index estimates as in Section~\ref{sec:matching},
since the slot weights sum to $\lambda_j$ in the target group and at
most $2m\theta_k$ in any earlier group. The bounds there on
$\sum_{k<j}\theta_k$ and $\sum_{\lambda<j}(\theta_\lambda/T_\lambda)
\sum_{k\le\lambda}\theta_k$ have absolute constants. Thus
\[
 V_j(x^0)\le\beta_j\theta_j^2
       \big((1+o(1))\lambda_j^2/T_j+O(m^2/K)\big).
\]
We have $\max_j \rho_j=o(1)$ and
$\sum_j g_j\rho_j=O(m^2 J/K^2)$, since
$\rho_j=O(mJ/T_j)$ before the last window,
$\rho_s=O(m^2J/K)$ and $\sum_{j<s}B_j/T_j=O(m)$.
The baseline estimate still holds. In the integral comparison
$\lambda_j\le\log(K/T_j)+O(1+\log J)$ adds at most
$O(m^2(1+\log J))$ to the sum and $\eta/\ln(1+\eta)\to1$.
This proves the claimed upper bounds after using the colour estimate
on the nonnegative excess only.

All choices use rational comparisons. For example
$\lceil h/\log h\rceil$ is the least integer $d$ with $h^d\ge 2^h$.
The number of colours, the number of candidate positions and the
lengths of the sums and products are polynomial in $N$. The product
of all denominators appearing in one evaluation, counting
multiplicities, has polynomial bit length as well. Use lexicographic
tie breaking. The resulting tables implement circuits by ordinary
selection. A failed size or feasibility check at a bounded small length
can return identical balanced tapes. Here the time parameter is the tape length $N$.
\end{proof}

\subsection{An exact threshold at rank one}\label{sec:finite}

We can sharpen~\eqref{eq:sign} at a single time. This section is
independent of the entropy estimate and the codes.
\begin{theorem}\label{th:threshold}
For every $a\ge1$ put $K=2^a$. Then
\[
 \delta_1(K+a+1)=\tfrac12(1-1/K),\qquad
 \min\{N:\delta_1(N)\ge\tfrac12(1-1/K)\}=K+a+1 .
\]
\end{theorem}

Ben Daniel's address pair~\cite[Proposition~1]{BDcomp} attains the
same distance using $K+2a$ bits. Overlapping the address windows
reduces this to $K+a+1$ bits. The upper bound on distance below
proves that this is the first length at which the value is attained.

For attainment use positions $1,\ldots,a$ as an address on one tape
and positions $2,\ldots,a+1$ on the other. Output the addressed bit
of the final $K$ bits. The two sign paths jump once at an identically
distributed time. Each digit of the second address must match an already
known bit of the first address. Thus address equality has probability
$1/K$ under every causal matching. Match the data bits on that event.
On the other events the later output is conditionally fair. This gives
$\rho=1/K$.

\paragraph{One critical time.}
Fix $a\ge1$ with $t=a+1<N$ and put $n=N-t$. We prove for any
balanced pair with equal rank one that
\begin{equation}\label{eq:critical}
         \rho\ge
          \begin{cases}
           1/n&n\ge K,\\
           (2K-n)/K^2&1\le n\le K .
          \end{cases}
\end{equation}
At $n=K$ this proves optimality. At $n=K-1$ it gives at least
$1/K+1/K^2$. Appending ignored bits preserves distance and equality
of rank one, proving first attainment.

To analyze the sign coupling in~\eqref{eq:sign}, at each time
use a shared independent fair sign $Z_i$ for nonzero jumps, and
independent private coins at zero jumps. Its kernels are exactly the
sign couplings. Given $Z_{<i}$ the two prefixes are independent.
A first-tape prefix has conditional weight relative to its original
weight equal to $\prod_{j<i}(1+Z_j\operatorname{sgn} A_j)$.
By the common path law the two conditional mean jump magnitudes
are thus the same function $h_i(Z_{<i})$. The resulting correlation
is $\sum_i C_i$ with $C_i=E h_i^2\ge\ell_i^2$, since off-time
increment products have expectation zero.

Write $x=\sum_{i<t} e_i$, $L=\sum_{i>t}(\ell_i-e_i)$, $U=K e_t$.
By~\eqref{eq:sign} and Cauchy's inequality,
\[
       \sum_{i<t}C_i\ge2x/K,\qquad
       \sum_{i>t}C_i\ge(1-x-U/K+L)^2/n .
\]
We show that this coupling or a local modification with gain
$\gamma\ge0$ in \emph{total} correlation satisfies
\begin{equation}\label{eq:gain}
          K^2(C_t+\gamma)+2K L\ge2U.
\end{equation}
Then $\rho\ge 2\max(y,0)/K+(1-y)^2/n$ with $y=x+U/K-L$.
Minimizing over real $y$ gives~\eqref{eq:critical}.

\paragraph{A reserve for partial jumps.}
From a node with sign mean $m$, the conditional expected sum of
$|A_i|-A_i^2$ over future jumps is at least
$b(|m|)$, where $b(z)=\max\{z,3z-1\}(1-z)$.
By backward induction from $b(1)=0$ it suffices to show
\[
 b(z)\le w-w^2+\tfrac12\big(b(z+w)+b(|z-w|)\big),
 \qquad 0\le z\le1,\quad 0\le w\le1-z .
\]
For $z\le1/2$ use $b(u)\ge u(1-u)$ on the right. The surplus is
at least $w(1-2w)$ for $w\le z$ and $2w(1-w)-z$ otherwise,
both nonnegative. For $w\le1/4$ use convexity of
$b(|z|)+3z^2=\max(|z|+2z^2,4|z|-1)$ to obtain surplus at least
$w-4w^2$. In the remaining interval $1/2\le z\le3/4$ and
$1/4\le w\le1-z$, the right side is concave in $w$ because
$z-w\in[0,1/2]$ and $z+w\in[3/4,1]$. At $1/4$ the bound was
proved and at $1-z$ there is equality.

\paragraph{Paying for a large jump.}
At time $t$ list the $K$ jump magnitudes on the length-$a$ prefixes,
in decreasing order, as $u,v_1,\ldots,v_{K-1}$. These multisets agree
by rank one. Write $V=\sum_j v_j$ so $U=u^2+\sum_j v_j^2$.
The bound $K^2 C_t\ge(u+V)^2$ gives~\eqref{eq:gain} unless
$D=2U-(u+V)^2>0$. Then $U\le u(u+V)$ implies $V<u$,
and each tape has a unique maximal prefix.

If either maximal prefix has an earlier nonzero jump, its compatibility
with the shared signs specifies a cylinder of probability $p\le1/2$.
The integral of $W=K h_t$ over this cylinder is at least $u$, by
the conditional weight formula. Its total integral is $u+V$.
Cauchy on the two parts gives
\[
  K^2 C_t=E W^2\ge u^2/p+V^2/(1-p)\ge2(u^2+V^2)\ge2U .
\]
Indeed the unconstrained minimizing mass on the cylinder is
$p(u+V)<u$. The displayed lower bound decreases until $p=u/(u+V)>1/2$.

Otherwise the maximal prefixes $P,P'$ and their siblings $Q,Q'$
all have zero mean, and every preceding jump on these routes was zero.
Let $v$ be the larger sibling magnitude at time $t$. Then
\[
 D\le(u-V)^2\le(u-v)^2,\qquad K L\ge b(u)+b(v).
\]
For the last inequality use the two prefixes on the tape with the
larger sibling jump, applying the reserve bound after time $t$.
If $u\le2/3$, then $2b(u)\ge u^2$. If $v>2u/3$, then
$u-v<v/2$ and $u-v\le1-v$, so $2b(v)\ge(u-v)^2$.
Either estimate proves~\eqref{eq:gain}.

It remains that $u>2/3$ and $v\le2u/3$.
At the pair of length-$(a-1)$ parents of $P,P'$ change the next
matching to pair $P$ with $P'$ and $Q$ with $Q'$. Keep all later
kernels. The four prefix pairs originally had probability $1/K^2$
each by the zero jumps. The diagonal masses double and the other
two disappear. The original continuation correlations at $(P,P')$
and $(Q,Q')$ are at least $u^2$ and zero by the nonnegative products
of simultaneous increments. At $(P,Q')$ take the sign $Z$ of the
maximal jump. Conditionally on this prefix pair,
$E|f-Z|=1-u$ and $E[Zg]\le v$ by the conditional means at the
next step. Thus this correlation is at most $1-u+v$, and the same
bound holds at $(Q,P')$.
Choosing the better of the two matchings gives
$K^2\gamma\ge u^2-2v-2(1-u)$. The excess of this lower bound plus
$2b(u)+2b(v)$ over $(u-v)^2$ is at least
\[
          2(3u-2)(1-u)+v(2u-3v)\ge0 .
\]
This proves~\eqref{eq:gain}. The change counted the whole remaining
correlation once, including possible later losses.
This finishes the proof of Theorem~\ref{th:threshold}.

\paragraph{Why equality fails at rank two on the same lengths.}
At $N=K+a+1$, equality in~\eqref{eq:critical} would require $y=0$.
The late square already contributes $1/K$. Thus $C_i=0$ through
time $t$, and $x=U=L=0$. All jumps have magnitude zero or one.
Every path has just one nonzero jump, at a predictable time $T$,
and equality in Cauchy's inequality makes $T$ uniform on the last $K$
positions. The output sign is then the fresh bit sign up to a flip
known from the past.

For $i\le t$ let $p_i$ be the vector of conditional probabilities
of these $K$ times. Its path law agrees on the two tapes under rank
two, as each entry can be read from a rank-one label. Since
$\{T=t+1\}$ is known at time $t$ and has probability strictly
between zero and one initially, for some $j\le t$ the first
coordinate of $p_j-p_{j-1}$ is nonzero with positive probability.
Let $s$ be its sign, and $s'$ its counterpart. Tilt the independent
kernel only at time $j$ by $1+ss'$. The new coincidence probability is
\[
   \frac1K+\sum_{i=t+1}^N \big(E[\ind{T=i}s]\big)^2>\frac1K .
\]
Indeed each expectation equals the expectation of the corresponding
coordinate of $p_j$ times $s$, and the first one equals the expected
absolute change. At any simultaneous read match the two output signs.
This cannot alter the coincidence event, as both read decisions are
then known. Unequal times contribute zero. This contradicts optimal
correlation $1/K$. Hence $\delta_r(K+a+1)<\delta_1(K+a+1)$ for $r\ge2$.

\subsection{Finite checks and their limits}\label{sec:finitechecks}

Two independent evaluations, by binary-tree matching and by optimizing
over address pairs, agreed on 16 small coded examples of ranks one
through five. For the two-stream schedule we checked the integer
parameters at $136\le N<100000$ and optimized the preliminary matching
at 22 selected lengths through 1024. The fallback formula there uses
the disjoint-interval argument. Tests of the multi-group construction
use reduced parameters. There were 17576 ordered address pairs in an exact timing test,
and 2360 checks of pairwise conditional averages in three reduced
examples of deterministic placement. Entropy estimates were tested
on 2805 pair/weight combinations with integer path counts and
floating-point logarithms. The proof at large widths does not rest
on the experiments.

At lengths one through six the rank-one maxima obtained by grouping
unordered types were $0,0,0,1/4,5/16,5/16$. For height six the
grouping avoids enumerating all pairs. When the two child means differ,
the first step separates the two groups of paths. Equal rank one then
permits aligning children with equal rank one. At height five an
exhaustive comparison, allowing all means, gives at most ten mismatches
for such a pair. When both children are balanced but their unordered
pairs of child means differ, these pairs have disjoint supports since
both average to $1/2$. Again the conditional path laws separate.
For equal pairs of means, group by the pooled paths of the four
grandchildren and minimize over both matchings. The resulting maximum
is 20 mismatches out of 64. This is finite evidence for small lengths.

\clearpage
\section{Odd threshold classes and growing ranks}\label{sec:odd}

This section addresses Problem~7 of Ben Daniel~\cite{BD} and gives
a complementary bound for Problem~8 when the rank grows. The classification and the binomial bound use only the definitions
of Section~\ref{sec:distance}. The final asymptotic estimate also
uses the entropy argument of Section~\ref{sec:entropy}. An unordered type is a
rooted full binary tree with Boolean leaf values, up to independent
reversals of siblings. We write $[A,B]$ for a parent and allow
repetitions. A \emph{colour} below is a label of a specified lower
rank and need not determine the type.

\subsection{Exchanging subtrees}

The two child $R_j$ labels determine the parent $R_j$. For $j=0$
average their means. For $j>0$, project to the child $R_{j-1}$
labels, compute the parent $R_{j-1}$ by induction and prepend it to
the mixture of the two child path laws. Also, the parent $R_j$ and
one child $R_j$ determine the other child $R_j$ by subtraction.
For $j>0$ first delete the initial entry of the parent's path law.

\begin{lemma}[Exchange rule]\label{lem:exchange}
For $t\ge1$ two trees have the same $R_t$ if and only if one can
be obtained from the other by sibling reversals and exchanges of two
entire subtrees whose roots have the same history of $R_{t-1}$
labels. History includes both the root of the full tree and the
root of the subtree being moved.
\end{lemma}
\begin{proof}
An exchange leaves all the strict ancestor labels of rank $t-1$
unchanged. The two sets of path suffixes are exchanged under identical
histories, so their combined path law is preserved.

Conversely, align the $R_{t-1}$ labels in increasing depth. The
root labels already agree. At nodes with the same aligned history,
the multiset of all their child labels is known by projection of
$R_t$ and uniformity at that depth. Each child label has a uniquely
determined partner under the last label in the history by subtraction.
Thus the multiset of unordered pairs is fixed, including pairs of
equal labels, whose multiplicity is half the count of that label.
Permute whole subtrees at these nodes to put their pairs in the
desired places and orient the children. This changes no earlier
aligned labels. At the final depth the labels give the leaf values.
\end{proof}

\paragraph{The even case, recalled.}
The next fact is Ben Daniel's even-height result
\cite[Theorem~3.1]{BD}\cite[Theorem~1]{BDcomp}. We give the short
exchange proof for use in the odd-height classification. Put $F_0=0,G_0=1$ and define
\[
 F_{j+1}=[[F_j,F_j],[G_j,G_j]],\qquad
 G_{j+1}=[[F_j,G_j],[F_j,G_j]].
\]
At height $2j$ the only nonsingleton $R_{j-1}$ class is
$\{F_j,G_j\}$ for $j\ge1$, and at smaller heights all such classes
are singletons. This is immediate for $j=1$ by counting ones.
For the induction step, at height at most $2j+2$ all subtrees at
depth at least three are rigid at rank $j-1$. Depth-one exchanges
are sibling reversals. Thus a change of type by the exchange rule
can occur only at depth two at height $2j+2$, exchanging $F_j,G_j$
under distinct parents. The two parents have equal $R_{j-1}$, so
the siblings of the exchanged nodes have equal $R_{j-1}$ by
subtraction. If this sibling label differs from that of $F_j,G_j$,
the siblings have identical types by induction, and the exchange
merely reverses the two parents. Otherwise all four grandchildren
are of types $F_j,G_j$. Only two of each allow different pairings,
and their histories agree. These two pairings give $F_{j+1},G_{j+1}$,
proving both claims by induction.
The distance is $d(F_j,G_j)=2^{-j}$. At each step the selector
of the previous two types is the first bit on one side and the
second bit on the other. The selectors are independent, halving
the previous distance.

\subsection{The complete odd-height rule}\label{sec:oddclass}

Take height $2t+3$, comparing at rank $t\ge1$. Thus the index in
Problem~7 is $t+1$. Call $R_{t-1}$ the colour. At depth two the
height is $2t+1$. The colour containing
\[
 P=[F_t,F_t],\qquad Q=[F_t,G_t],\qquad S=[G_t,G_t]
\]
will be called central. These three have the same colour by the even
result. A \emph{pattern} of one child of the root is the unordered
pair of colours of its two children. Every tree has two patterns.

\begin{theorem}\label{th:odd}
The complete invariant for $R_t$ at height $2t+3$ is the multiset
of the two patterns together with the following information for
each distinct pattern. Pool the actual grandchild types of all its
occurrences. Keep this multiset up to the single reversible rule
\begin{equation}\label{eq:rewrite}
                   P+S\longleftrightarrow Q+Q .
\end{equation}
Equivalently keep every other multiplicity and the total number of
$G_t$ slots among $P,Q,S$. Every class has size at most five.
At every $t\ge1$ there are exactly two classes of size five and
eight classes of size four.
\end{theorem}

\begin{proof}
By the exchange rule and rigidity below height $2t$, only depths
two and three matter. At depth two an exchange between the two
parents requires equal parental colour and one common child
colour. Subtraction makes both patterns identical. Conversely if
the patterns agree then equal-colour grandchildren can be exchanged
freely, because the two parental colours agree. In particular every
pairing respecting the pattern is possible.

At depth three a nontrivial exchange must interchange $F_t$ and
$G_t$. Write $X$ for their common colour. The two grandparents of
the exchanged nodes belong to equal patterns if they are distinct,
by the same subtraction argument one level higher. The two parents
of the exchanged nodes have equal colour, so the siblings of the
exchanged nodes have the same colour as each other. If this colour
is different from $X$, their types are identical by the even result.
The exchange then merely permutes two whole grandchild types.
Otherwise it redistributes the $F_t,G_t$ slots among $P,Q,S$.
Up to permutations the only nontrivial step is~\eqref{eq:rewrite}.
The step is always allowed within one pattern group because the
histories match. At a fixed total, repeatedly replacing $P+S$ by
$Q+Q$ leaves a unique multiset containing at most one of the types
$P,S$. This proves completeness.

The central colour contains exactly five types. For $t=1$ it is the
set of balanced height-three types, obtained by pairing child counts
$0+4,1+3,2+2$, with two choices of a type of count two.
For $t>1$ apply the invariant just proved at height $2t+1$ to $P$.
All four grandchildren there have the preceding central colour
and the pool uses only the preceding three distinguished types,
with total four $G_{t-1}$ slots. The three possible count patterns
for the four items, writing $0,1,2$ for the three slot counts, are
$0022,0112,1111$. They give respectively two, two and one pairings.
In either case the five types can be displayed as
\[
  P=00110011,\quad Q=00110101,\quad S=01010101,\quad
  D=00001111,\quad E=00010111,
\]
where a digit now stands for a subtree $F_{t-1}$ or $G_{t-1}$
and consecutive pairs are bracketed recursively.

If the two patterns differ, their two pools each have only two items.
Only a pattern consisting of two central colours can admit the rewrite, so there are
at most two types in the class. If both patterns are the same with
two different colours, think of two rows with one column of each
colour. Each column gives an unordered pair. There are at most two
ways to match the columns. Only a central column can have a second
representation, and its extra representation $Q,Q$ allows just
one matching. Thus there are at most three types.
If all four colours agree and are noncentral, a fixed multiset of
four items has at most three pairings.

It remains to consider four central items. Fix the numbers $d,e$ of
$D,E$ and the total $j$ of $G_t$ slots in the other $k=4-d-e$
items. For clarity, the following table counts the resulting
\emph{classes} by size, summing over all $d,e,j$ at fixed $k$.
\[
 \begin{array}{c|rrrrr}
 k\backslash\text{size}&1&2&3&4&5\\\hline
 0&4&1&0&0&0\\
 1&6&6&0&0&0\\
 2&0&10&2&2&1\\
 3&4&4&0&6&0\\
 4&4&0&4&0&1\\\hline
 \text{total}&18&21&6&8&2
 \end{array}
\]
Here is a short way to reproduce every entry. For each
$0\le j\le 2k$ and $0\le d\le 4-k$ set $e=4-k-d$. Sum over the
nonnegative triples $x+y+z=k$, $y+2z=j$. Each triple contributes
the number of pairings of multiplicities $(x,y,z,d,e)$.
According to the partition of four after removing zeros, the
contributions are $1,1,2,2,3$ for $4,31,22,211,1111$, respectively.
Tally the resulting sum once. This proves the size claims.
\end{proof}

\paragraph{Counting all the classes.}
Write $S_0$ for the number of types at height $2t+1$ and
$n_i$ for the sizes of its noncentral colour classes, one entry
per class. Put $u_i=\binom{n_i}{2}$ and $a=\binom{S_0+1}{2}$.
The numbers $N_j$ of classes of size $j$ at height $2t+3$ satisfy
\begin{align*}
 N_2&=a-15+\sum_{i<j}u_i u_j+\sum_i(n_i+9u_i)
           +\sum_i\left(u_i+n_i\binom{n_i-1}{2}\right)+21,\\
 N_3&=\sum_i\left(u_i+\binom{n_i}{4}\right)+6,\qquad
 N_4=8,\quad N_5=2,\qquad
 N_1=\binom{a+1}{2}-\sum_{j=2}^5 j N_j .
\end{align*}
For distinct patterns the pattern with two central colours contributes one
exceptional class of pairs and its partner has $a-15$ possible types.
For a repeated pattern with two different noncentral colours both
columns must contain two distinct items to allow two matchings.
With one central column its fifteen unordered pairs consist of
four ordinary repeats, nine ordinary distinct pairs and the exceptional
pair of possibilities $P,S$ or $Q,Q$. A repeated noncentral item
and the exceptional column give size two. A distinct noncentral
pair gives size two with each ordinary distinct pair and size three
with the exceptional column. For a homogeneous noncentral pattern,
multiplicities $22,211$ give size two and $1111$ gives size three.
The central table gives the constants. At height three the counts
by size are $(4,0,4,0,1)$, by the number of ones. Removing one
size-five class at each input step accounts for the distinguished
central colour. At height five this gives
$(25822,439,18,8,2)$, recovering the 467 nonsingleton classes
reported in \cite[Problem~7]{BD} and \cite[Remark~1]{BDcomp}.
The formulas give the complete size distribution at every height
$2t+3$, including the two classes attaining size five.

\subsection{The distance at the two threshold lengths}

\begin{theorem}\label{th:odd-distance}
For $t\ge1$,
\[
       \delta_t(2t+2)=2^{-t-1},\qquad
       \delta_t(2t+3)=5\cdot 2^{-t-3}.
\]
Both maxima stay the same if we allow an arbitrary common mean.
\end{theorem}
\begin{proof}
The even value follows from the selector pair above. For the odd
value let $D_t$ denote the maximum with arbitrary common mean.
Use $D_0\le 1/2$ by independent matching. For two distinct patterns
at most one child changes, at cost at most $2^{-t-1}$ in that child.
For a repeated pattern with two colours at least one column has
a fixed multiset. Match it exactly. The other column costs at most
$D_{t-1}$, giving a total at most $D_{t-1}/2$. For four identical
noncentral colours we can match at least two of the four items
exactly. Indeed any bijection matching items defines a bipartite
multigraph on the two pairs of parents, with all degrees two. A
perfect matching aligns at least one item per parent. This gives
the same bound.

For four central items, use the height-three displays to measure
distances between these height-$(2t+1)$ types in units
of $2^{1-t}/8$ using the eight-digit displays above. Distinct leaf
digits stand for two types at distance $2^{1-t}$.
In order $P,Q,S,D,E$, taking minima of the two child assignments
recursively gives the cost matrix
\[
  \begin{pmatrix}
  0&2&4&4&2\\
  2&0&2&4&2\\
  4&2&0&4&2\\
  4&4&4&0&2\\
  2&2&2&2&0
  \end{pmatrix}.
\]
Sum the four matched costs and multiply by $2^{1-t}/32$.
For the same multiset two exact matches give sum at most eight.
For one rewrite align one unchanged item. In the opposite parents
on both sides there remains at least one changed item, so match two
such items at cost two. The other costs are at most four each.
Two rewrites in the same direction change $P,P,S,S$ to four copies
of $Q$, costing eight. These cases cover any two pools since the
number of $S$ items differs by at most two at fixed slot total.
Thus $D_t\le 5\cdot2^{-t-3}$ by induction. The balanced pair
\[
           [[D,D],[Q,Q]],\qquad [[D,P],[D,S]]
\]
has equal rank by the rule and sum ten under either parent assignment.
This attains the upper bound.
\end{proof}

\subsection{An upper tail for the distance at high rank}\label{sec:hazard}

\begin{theorem}\label{th:hazard}
For $r\ge1$ and $N\ge2r+2$,
\[
    \delta_r(N)\le
      \tfrac12\Pr\{\operatorname{Bin}(N-r-2,1/2)\ge r\}.
\]
It is zero at smaller lengths. In particular for every fixed $\gamma>0$
and $r\ge(1/3+\gamma)N$ it is at most
$\frac12\exp(-9\gamma^2N/2)$.
This gives a sufficient regime for exponential decay. It does not
assert a transition at $1/3$.
\end{theorem}

\begin{proof}
Say that two rank-$t$ laws \emph{overlap} if their supports share
a path, with $t\ge1$. At positive remaining height there are two matching rules.
\begin{enumerate}
\item From equal $R_t$, one step can give overlap at rank $t$ on
both outcomes. Dropping the initial label gives equal mixtures of
child path laws. The bipartite graph connecting overlapping child
laws has no isolated vertex. With two children on each side this
gives a perfect matching.
\item From overlap at rank $t$, one step can give equal $R_{t-1}$
on both outcomes and retain overlap at rank $t$ on at least one.
Indeed choose children on a shared path. They share its suffix.
Both the parent and selected child labels of rank $t-1$ agree, so
the remaining child labels agree at rank $t-1$ by subtraction.
\end{enumerate}
Thus two steps always retain at least the next lower rank.
To do better, start a stage at equal rank $t$ with one mandatory step
of rule 1, then make successive trials by rule 2 while the overlap
lasts. Designate an outcome retaining overlap by zero. A loss can
only occur on a one. After a loss start the next stage at equal
rank $t-1$. If the tape ends while there is overlap, the outputs agree.

Use independent fair streams to realize the mandatory steps and
trials. This is causal since each matching and orientation is chosen
before drawing the next bit. Additional successes on ones can only
delay the losses. For $k\ge 1$ let $T_k$ count the trial coins through
the $k$th one, set $T_0=0$ and let $Y_k=k+T_k$. For $0\le b\le r$, stop immediately after the $(r-b)$th loss of
overlap, stopping at the root if $b=r$. Call this event arrival
at stage $b$. On arrival the pair has equal $R_b$. Its elapsed
time is at least $Y_{r-b}$, since each completed stage used one
mandatory step and each loss consumed a distinct trial one.
The value of $Y_{r-b}$ is then known from the exposed coins.
If the leaves are reached before this stopping rule fires, the
signs agree. We may complete the unused coin streams independently
on those histories.

Let $\bar c_b(n)$ be the minimum optimal sign correlation with equal
rank $b$ allowing arbitrary common mean. Set it to one for $n\le1$.
Appending ignored bits shows it is nonincreasing. Optimize the
remaining matching on arrival. Consequently
\begin{equation}\label{eq:transfer}
       c_r(N)\ge\bar c_r(N)\ge E\,\bar c_b(N-Y_{r-b}).
\end{equation}
For $b=0$ the minimum is zero at lengths at least two by independent
matching and two distinct dictators. This proves the binomial bound,
since $Y_r\le N-2$ requires at least $r$ ones in $N-r-2$ trials.
The exponential estimate follows from the fair-binomial tail bound
$\Pr\{\operatorname{Bin}(n,1/2)-n/2\ge u\}\le\exp(-2u^2/n)$.
For example apply the exponential moment method using
$\cosh(x/2)\le\exp(x^2/8)$ and minimize over $x\ge0$.
\end{proof}

Since $Y_k\ge2k$, a deterministic consequence of~\eqref{eq:transfer}
is $c_r(N)\ge\bar c_b(N-2r+2b)$. For a stronger asymptotic
version let $D=N-3r+6$. Uniformly for $r\ge2$ and $D\to\infty$,
\begin{equation}\label{eq:shift}
 c_r(N)\ge
 \frac1D+\frac{(\ln2)(\log D)^3/3-O((\log D)^2\log\log D)}{D^2}.
\end{equation}
Indeed the entropy argument for rank two permits bias. Put
$z=(Ef)^2$. Retain the empty term $z$ in the sum of squares. Then
$\sum e_i=1-z$ and, with $D'$ denoting the loss called $D$ in
Section~\ref{sec:entropy},
\begin{align*}
 z+\sum e_i^2&=1/n+(1-2/n)z+\sum(e_i-1/n)^2,\\
 z+(1-z+D')^2/n&\ge1/n+(1-2/n)z+2D'/n .
\end{align*}
These give the two initial estimates used there. All later bounds use
the same conditional variance and remain valid. Thus $\bar c_2(n)$
is bounded below, for large $n$, by
$g(n)=1/n+((\ln2)(\log n)^3/3-C(\log n)^2\log\log n)/n^2$
for an absolute $C$. This function is eventually decreasing and
convex by differentiation. Its tangent at $D$ lies below
$\bar c_2(n)$ for every positive integer $n$ when $D$ is large,
since its intercept tends to zero and the finitely many remaining
correlations are positive by the singleton bound. For arguments
at most zero cap the tangent at one.

In~\eqref{eq:transfer} take $b=2$, $k=r-2$. The times between
successive ones are independent geometric variables with mean and
variance two, so $EY_k=3k$, $\operatorname{Var}Y_k=2k$.
The tangent at argument $N-Y_k$ has mean $g(D)$ and variance
$O(r/D^4)$. Clipping at one loses at most twice this variance in
expectation, by $(u-a)_+\le u^2/a$ for $a=1-g(D)\ge1/2$.
This proves~\eqref{eq:shift} for $r\le4D^2$.
For $r>4D^2$ use the binomial bound with $N-r-2=2r+D-8$.
By symmetry its complementary probability is at least $1/2$
minus at most $D/2+O(1)$ central atoms, each at most
$(1+o(1))/\sqrt{\pi r}$ by Stirling's formula. This is bounded
away from zero, more than required.

\paragraph{Finite checks.}
At height five a direct enumeration of all $26796$ unordered types
compared the invariant to actual path laws in both directions.
At $t=1,\ldots,6$ we tested all 120 pairings of pairs of the
five central types up to sibling permutations, plus selected mixed
examples. Only the first height used the full type set. The recurrence
predicts $359209999$ classes of size two and $570$ of size three at
height seven. Those counts are predictions from the formula.

\clearpage
\section{How far the fixed-rank asymptotic extends}\label{sec:window}

The binomial bound keeps track of successful steps within one level.
Here we keep track of the first rank at which a bit can distinguish
two children. A bit can be charged this way at only one rank. This
gives a stronger result away from the first nonrigid lengths.

\begin{theorem}\label{th:window}
For $r\ge1$ and $N\ge2$,
\begin{equation}\label{eq:distanceproduct}
 \delta_r(N)\le \frac12\big(1-2^{-(N-1)/r}\big)^r
 \le \frac12\exp\big(-r2^{-(N-1)/r}\big).
\end{equation}
For $2\le r\le N/(512\lceil\log N\rceil)$ the following order
holds uniformly,
\begin{equation}\label{eq:growth}
 c_r(N)=\frac1N+\Theta\!\left(
          \frac{r\log N+(\log N)^3}{N^2}\right).
\end{equation}
For any integer sequence $r=r(N)\ge1$,
\[
   c_r(N)\sim 1/N\quad\Longleftrightarrow\quad r=o(N/\log N).
\]
\end{theorem}

\begin{proof}
We first couple the tapes until the rank has fallen to a chosen level.
The initial comparison then leaves a controlled continuation at that
level.
\paragraph{Success along one fixed input.}
On a complete first tape $x$ let $V_j(x,i)$ count steps up to and
including time $i$ where its two possible children have different
$R_j$ labels. Put $B_j(x,i)=V_j(x,i)-V_{j-1}(x,i)$ for $j\ge1$.
By projection, $B_j$ counts first distinctions at rank $j$. Thus
$\sum_{j=1}^r B_j(x,i)\le i-V_0(x,i)$.

Start an attempt at level $j$ at a pair with equal $R_j$. We seek
to preserve equality of $R_{j-1}$ along the remaining paths.
At each step compare the two multisets of child $R_{j-1}$ labels.
One common label forces equality of the multisets by subtraction.
If they agree and contain two distinct labels, align them. If all
four are identical, use independent bits. In the disjoint case stop
this attempt \emph{before} drawing the bit. We may start the next
attempt at level $j-1$ at the same nodes since their own $R_{j-1}$
labels agree. The next positive level can always make a first step
by projection of its path law.

Condition on $x$ and on any joint past at which the attempt begins
after $s<i$ steps. One may sample $x$ first because the second bits
are generated from the current first bit, the joint past and independent
coins. Put $v_l=V_l(x,i)-V_l(x,s)$. Let $\alpha$ be the sequence of
first $R_{j-1}$ labels from this node through time $i$, and let $p$
be its probability under a fresh fair path in either residual tree.
These probabilities coincide by equality at rank $j$. We have
$p\ge 2^{-v_j}$. Indeed, descend the fixed first path. If child
$R_j$ labels agree then the two probabilities of the required
remaining label sequence agree. Otherwise following the specified
child costs at most a factor two.

The conditional probability of preserving $R_{j-1}$ through time $i$
in this attempt is \emph{exactly} $2^{v_{j-1}}p$. There are
$2^{i-s}p$ compatible second paths. On each, every split counted in
$v_{j-1}$ forces the correct edge, and every other bit costs $1/2$.
Conversely a compatible path never encounters disjoint child labels.
Hence this conditional probability is at least
$2^{-(v_j-v_{j-1})}\ge 2^{-B_j(x,i)}$.

Run attempts from $r$ down through $b+1$, for $0\le b<r$.
Whatever the random start times, the bound is valid for the same
fixed $x$ and $i$ at each start before $i$. Successive conditioning
therefore bounds the probability that these attempts are exhausted
before drawing bit $i$, given $x$, by
\[
        \prod_{j=b+1}^r\big(1-2^{-B_j(x,i)}\big).
\]
There is no independence assumption on the attempts. On any path with
$A_i\ne0$, the step at $i$ contributes to $V_0$. Thus the sum of
the $B_j$ is at most $i-1$. With $a=r-b$, concavity of
$\ln(1-2^{-u})$ for $u>0$ bounds the product by
$1-w_i(a)$, where
\[
             w_i(a)=1-\big(1-2^{-(i-1)/a}\big)^a .
\]
A zero among the counts makes the product zero.

\paragraph{Stopping at a lower rank.}
Take $b=0$ and use independent bits after exhaustion. The mean
increments agree through each successful step. After exhaustion
their product has conditional expectation zero. Exhaustion before a
step is determined by the joint past, and off-time terms vanish by
conditional fairness. Since $A_i^2$ is determined by the first
tape, this proves
\[
       \rho\ge\sum_i e_i w_i(r)\ge w_N(r)
\]
for balanced tapes, giving~\eqref{eq:distanceproduct}.

Now take $b=1$ and $a=r-1\ge1$. Stop after $T<N$ steps or when
the attempts are exhausted, whichever comes first. The stopping time
$\tau$ leaves equal rank one with common mean $z=M_\tau$.
Conditional on that history, the sign coupling guarantees at least
\[
      z^2+\frac{(1-z^2)^2}{N-\tau}\ge \frac1N+(1-2/N)z^2 .
\]
By stopped orthogonality,
$E z^2=\sum_{i\le T} E[A_i^2\ind{\tau\ge i}]$.
Writing $u_T=(1-2/N)w_T(a)$ and $x_T=\sum_{i\le T} e_i$,
we obtain, for $N>2$,
\[
       \rho-1/N\ge u_T x_T .
\]
The sign coupling from the root separately gives
$\rho\ge(1-x_T)^2/(N-T)\ge(1-2x_T)/(N-T)$.
These are bounds on the same optimum. Eliminating $x_T$ gives
\begin{equation}\label{eq:stop}
 c_r(N)-\frac1N\ge \frac{T}{N(N-T+2/u_T)}.
\end{equation}
Set $l=\log N$ and $T=\lfloor a(\log(aN)-2\log l)\rfloor$.
In the range of~\eqref{eq:growth}, $1\le T<N$ for large $N$.
From $1-(1-v)^a\ge av/(1+av)$ for $0\le v\le1$ we get
$2/u_T=O(1+2^{(T-1)/a}/a)=O(N/l^2)$. In particular
\[
 c_r(N)-1/N\ge \big(a\log(aN)-O(a\log l)\big)/N^2 .
\]
Combining this with~\eqref{eq:entropy} gives the lower order
in~\eqref{eq:growth}. The upper order is the construction of
Section~\ref{sec:distance}. For the equivalence, the forward implication
follows by contradiction. On any subsequence with $r\ge cN/\log N$
for fixed $c>0$, monotonicity allows comparison to
$\lfloor c'N/\log N\rfloor$ for $0<c'<\min(c,1/512)$.
Then $Nc_r(N)$ is bounded away from one. The reverse implication
uses~\eqref{eq:growth} and the rank-one formula.
\end{proof}

\paragraph{The two corrections can be added in a shorter range.}
For $2\le r=O(l^2)$ put $a=r-1$ and take $T$ as in the proof.
Then
\[
 c_r(N)\ge\frac1N+
 \frac{(\ln2)l^3/3+a\log(aN)-O(l^2\log l)}{N^2}.
\]
Indeed assume $\rho-1/N=O(l^3/N^2)$ with a sufficiently large
constant, the other case being immediate. Then $x_T=O(l/N)$
by $u_T x_T\le \rho-1/N$. The first term in~\eqref{eq:cross}
is at least $(1-x_T)^2/(N-T)\ge 1/N+(T-O(l))/N^2$.
The forecast proof of~\eqref{eq:entropy} still bounds the second
term there with the same leading coefficient, since
$D=O(l^3/N)$ and $\sum(e_i-1/N)^2=O(l^3/N^2)$ suffice throughout.
Thus we add two terms of a single coupling, using the other coupling
only to constrain its energy profile.

\subsection{The transition for distance itself}

The condition $c_r\sim1/N$ asks for the sharp leading gap below $1/2$.
A different question asks only whether $\delta_r\to1/2$.
For arbitrary integer sequences of positive ranks we obtain
\begin{align*}
 r\le N/(2\log N)&\quad\Longrightarrow\quad\delta_r(N)\to1/2,\\
 r\ge(1+\varepsilon)N/\log N&\quad\Longrightarrow\quad\delta_r(N)\to0
                       &&(\varepsilon>0\text{ fixed}).
\end{align*}
The second assertion follows immediately from~\eqref{eq:distanceproduct}
since $r2^{-(N-1)/r}$ tends to infinity. That bound also gives
exponential decay whenever $r/N$ stays bounded below by a positive
constant. For $2r+2\le N$ the even selector pair gives
$\delta_r(N)\ge2^{-r-1}$ by padding.

For the first assertion take $h=2d$ with $d=\lfloor\log N\rfloor-1$.
Identify each $h$-bit colour with $(a,b)\in\mathbb F_{2^d}^2$.
Begin with the two disjoint $h$-bit words of Section~\ref{sec:codes}.
For $r-1$ successive updates use two consecutive fresh $d$-bit
words $X,Y$ and output
\[
                        (Y,\ X+aY+bY^2).
\]
For every fixed colour this is a permutation of the raw words.
Starting from distinct colours, a collision requires $Y=Y'$ and
$(a+a')Y+(b+b')Y^2=X+X'$. Conditional on both first words and
the entire earlier history, the first tape's $Y$ is uniform under
any causal matching. The nonconstant polynomial equation has at most
two roots. Hence the conditional chance of collision is at most
$2^{1-d}$. We do not condition on $Y=Y'$.

Take a power of two $u$ with $h\le u<2h$. Use the polynomial code of
Section~\ref{sec:codes} on $u$ sites over $\mathbb F_u$, now with
degree at most $d_0=\lceil h/\log u\rceil-1$. Use $\log u$ fresh
selector bits to choose a site, followed by $u$ intervals of length
$u$. Read one bit in the selected interval, at the position specified
by the site's code symbol. This gives balanced output at every colour.
All updates have a common uniform rank-zero law. The final read has
a common balanced rank-zero law. By rank lifting, the final pair agrees
at rank $r$. For distinct last colours coincident reads require the
first uniform selector to be among at most $d_0$ agreements.
Different times give disagreement probability $1/2$. Consequently
\[
 \delta_r(N)\ge \tfrac12(1-2^{-h})(1-2^{1-d})^{r-1}(1-d_0/u).
\]
In the asserted range $(r+1)h\le N-N/\log N+O(\log N)$,
leaving room for $\log u+u^2=O((\log N)^2)$ additional bits.
The middle factor tends to one since $r2^{1-d}=O(1/\log N)$,
and $d_0/u\to0$. This proves the claimed limit.
The exact constant or window for this change in the distance
remains open.

\subsection{Optional strengthening by a public table}\label{sec:masks}

The field update just given is explicit. With an existence argument
we can improve the range for convergence of the distance to $1/2$.
Put $f_*=\tfrac12\log(8/3)=0.707518\ldots$.

\begin{proposition}\label{pr:mask}
For fixed $0<\epsilon<f_*$, if $r\to\infty$ and
$r\le(f_*-\epsilon)N/\log N$, then $\delta_r(N)\to1/2$.
\end{proposition}
\begin{proof}
Use a width $h=kd$ with even $d\asymp h^{2/3}$ and
$k\asymp h^{1/3}$, specified below. Set $M=2^h$, $L'=(k-1)d$.
View each colour $c$ as $2k$ coefficients of the polynomial
\[
 P_c(w)=\sum_{b=0}^{2k-1} c_b w^{2^b}
       \quad\text{over }\mathbb F_{2^{d/2}},\qquad
 W_c(w)=(w,P_c(w)).
\]
For distinct $c,c'$ the equation $W_c(w)+W_{c'}(w')=v$ has at most
$2^{2k-1}$ solutions. Its first component fixes $w+w'$ and the second
then gives a nonconstant polynomial equation in $w$ by additivity.

Independently for each $c$ and $2\le i\le k$ choose a uniform
$d/2$-subset $S_{c,i}$ of $d$ positions. The table will be fixed
and visible to the matcher. For input colour $c$ update on $k$
successive fresh $d$-bit words $X_i$ by outputting
\[
 U_k=X_k,\qquad
 U_{i-1}=X_{i-1}+ W_c(X_i|_{S_{c,i}}),\qquad 2\le i\le k.
\]
Use the additive binary coordinates of the field and list positions
in increasing order. Backwards substitution makes this a permutation.
Let $D(c,c')$ be the sum of the sizes of the symmetric differences
of the corresponding subsets. At distinct inputs, conditional on
any past at the start of the update, collision probability is at most
\[
             p(c,c')=2^{2k^2-L'/2-D(c,c')/2}.
\]
Indeed, given the past through block $i-1$, equality of the two
output blocks $i-1$ requires one of at most $2^{2k-1}$ pairs of
restrictions in block $i$. Each costs a factor $1/2$ per distinct
requested time. Multiply over $i$, since all earlier requirements
are then known, and drop the final output constraint.

We need control of $D$ after the \emph{preceding} update, even
with the same table. For independent table rows the expectation of
$2^{-D}$ is at most
\[
 B=\left((3/2)^d/\binom d{d/2}\right)^{k-1}
 \le(d+1)^{k-1}(3/4)^{L'} .
\]
This follows by fixing one subset and summing over the entire binary
cube for the other. Thus $\Pr(D\le a)\le p_a=\min(1,2^aB)$
for $0\le a\le L'$.

Fix the input choices and $a$, allowing an identity update on either
side. Expose just the rows of the at most two named input colours.
This fixes the two output permutations, leaving the other rows
independent with their original law. Since $\binom d{d/2}\le 2^d$,
we have $B\ge(3/4)^{L'}\ge1/M$. Put
$s=2^{\lfloor\log(1/p_a)/2\rfloor}$, so
\[
  \frac1{2\sqrt{p_a}}<s\le\frac1{\sqrt{p_a}}\le\sqrt M.
\]

For any deterministic causal matching from a fixed joint past, a
first-tape prefix uniquely determines the paired second-tape prefix.
At each first-tape node one bit specifies whether to swap its two
children on the second tape. Write $\ell=h-\log s$. The $2^\ell-1$
first-tape nodes above depth $\ell$ therefore give at most
$2^{2^\ell-1}\le2^{M/s}$ distinct prefix matchings. A fixed prefix
matching pairs $M/s$ prefixes, each with $s$ completions on either
side. It permits exactly $(M/s)s^2=Ms$ ordered pairs of full raw words.
Applying the two fixed output permutations gives the same number
of allowed ordered colour pairs.

A full deterministic matching induces a directed permutation on these
colours. Discard loops and remove the at most four edges incident to
exposed colours. If at least $3b$ remaining edges satisfy $D\le a$,
a greedy choice finds $b$ with disjoint endpoint sets. In the directed
permutation each chosen edge rules out at most three edges including
itself. Put $b=16M/s$, an integer. For one fixed prefix matching,
each specified set of $b$ allowed edges with disjoint unexposed
endpoints uses $2b$ independent rows. For each such set, the probability
that all its edges have $D\le a$ is at most $p_a^b$. There are at most
$\binom{Ms}{b}$ sets with disjoint unexposed endpoints. If $b>Ms$, the
event is empty. Otherwise the union bound gives
\[
  \binom{Ms}{b}p_a^b
  \le \left(\frac{\ee Ms p_a}{b}\right)^b
  \le (\ee/16)^b ,
\]
using $s^2p_a\le1$.

The conditional union bound over the prefix matchings is at most
\[
  2^{M/s}(\ee/16)^{16M/s}
     =\exp\big(-(63\ln 2-16)M/s\big).
\]
It holds for every value of the exposed rows. Averaging over them
and summing over at most $(M+1)^2$ input choices and $L'+1$ thresholds
gives $o(1)$, since $M/s\ge\sqrt M$ and $L'\le\log M$. Fix a single
table avoiding these events for all choices. The first raw word is
uniform, so each directed edge of a full deterministic matching has
probability $1/M$. Counting close nonloop edges and taking mixtures
of deterministic matchings gives, for any causal matching of this
fixed public table,
\[
 \Pr(u\ne v,\ D(u,v)\le a)\le (3b+4)/M\le100\sqrt{p_a}.
\]

Thus, conditional on the past \emph{before} this preceding update,
\begin{align*}
 E[\ind{u\ne v}p(u,v)]
 &\le100\cdot2^{2k^2-L'/2}
       \sum_{a=0}^{L'}2^{-a/2}\sqrt{p_a}\\
 &\le100(L'+1)2^{2k^2}(d+1)^{(k-1)/2}(3/8)^{L'/2}
       =:\zeta_h=2^{-f_*h+O(h^{2/3})}.
\end{align*}
By successive conditioning this bounds the probability of passing
from distinct to equal colours at the next update. Intermediate
distinctness stays inside the expectation. Generate all labels even
after a collision. The two independent initial colours are covered
by the identity option, as their law is a mixture of matchings.
By a union bound, initial or later equality costs at most
$2^{-h}+(r-1)\zeta_h$. Apply rank lifting and the same final
selector and code as above. This yields
\[
  \delta_r(N)\ge\tfrac12(1-2^{-h}-(r-1)\zeta_h)(1-d_0/u).
\]
Here $u$ again denotes the code length, distinct from a variable
output colour in the estimate.

Finally take $R=\log r$, $H=R/f_*+R^{5/6}$,
$d=2\lceil H^{2/3}/2\rceil$, $k=\lceil H/d\rceil$.
Then $H\le h<H+d$, so $r\zeta_h=o(1)$ and
$(r+1)h+\log u+u^2\le((f_*-\epsilon)/f_*+o(1))N$.
Pad unused bits at the end. The trivial upper bound $1/2$ proves
the limit. No efficient uniform choice of this table is asserted.
\end{proof}

\appendix
\section{Uniform cosine tables from Belov and Konyagin}\label{app:kernel}

We prove Lemma~\ref{lem:kernel} by truncating the explicit sine series in
Belov and Konyagin~\cite[Theorem~0.3]{BK}. Their construction follows the
work on nonnegative trigonometric polynomials in \cite{Belov}.
Their Corollary~0.2 uses this series for explicit nonnegative cosine
polynomials with constant term $O((1+\ln t)^5)$. The separate
$O((1+\ln t)^3)$ existence bound in their Theorem~0.5(2) uses the
probabilistic construction of Theorem~0.4(2) via Theorem~5.2 and
Corollary~5.4. We use the explicit series to obtain both the pointwise
lower bound in~\eqref{eq:cos} and polynomial-time generation of the
step tables.

\paragraph{Truncating the sine series.}
Theorem~0.3 of Belov and Konyagin
\cite[Russian original, p.~36, equations (0.34)--(0.36)]{BK}
allows any $q\ge 2^9$. Set $q=512$ and $\nu(j)=1+\lfloor\ln j\rfloor$.
The series uses one copy of $1$ and one term for every listed triple,
counted with multiplicity
\[
  \lambda_{j,p,k}=\frac{2^jp}{2k-1},
  \qquad j\ge1,\quad p\le qj^2\text{ an odd prime},\quad
  1\le k\le p\nu(j).
\]
In the proof in Section~4
\cite[English edition, pp.~1153--1157]{BK} these lengths are
$pN(j)/(k-\tfrac12)$ with $N(j)=2^{j-1}$.
The choice $q=512$ satisfies the proof's conditions (4.21), in
particular $\ln(4q)<3q/(40\pi)$.
Writing $\Lambda_\infty$ for the whole family, equation~(0.36) gives
\[
  \sum_{\lambda\in\Lambda_\infty}\sin(\pi x/\lambda)
       >q(1+\ln x)^4\qquad (x\ge1/2).
\]
Use the finite multiset $\Lambda$ obtained by retaining
$j\le J=128(m+1)$ together with the initial length $1$.
For fixed $j,p$ the sum of the reciprocal lengths is
$2^{-j}p\nu(j)^2$. Since $\nu(j)\le j$ and the sum of primes through
$qj^2$ is at most $(qj^2)^2$, for $0\le x\le M$ the discarded sine terms
have total absolute value bounded by
\[
 \pi M q^2\sum_{j>J}2^{-j}j^6
 \le 32M q^2\,2^{-J/4}<\tfrac14 .
\]
For the middle bound use $j^6\le2^{3j/4}$ for $j\ge64$ and sum a
geometric series with ratio $2^{-1/4}<7/8$. Thus the finite sine sum
exceeds one for $1/2\le x\le M$, since
$q(1-\ln2)^4-\tfrac14>1$.
For $1/\pi\le x\le1/2$, all sine arguments are in $[0,\pi/2]$
because the lengths are at least one. The lengths $1$ and $6/5$
alone contribute at least $\sin(1)+\sin(5/6)>1$. The second length
comes from $(j,p,k)=(1,3,3)$. We have shown
\begin{equation}\label{eq:sines}
       \sum_{\lambda\in\Lambda}\sin(\pi x/\lambda)\ge1
                         \qquad (1/\pi\le x\le M).
\end{equation}

\paragraph{The cosine coefficients and the lower bound.}
Write $B_*=|\Lambda|$, with multiplicity. For $1\le t\le M$ put
\[
 T_t(\theta)=2B_*+
 \sum_{\lambda\in\Lambda}\sum_{a=1}^{\lfloor t/\lambda\rfloor}
                   \cos(a\theta).
\]
The length $1$ supplies all frequencies through $t$.
For every other length, $\lambda_{j,p,k}>2^{j-1}/\nu(j)\ge1$.
Hence $c_{1,1}=1$ and $1\le c_{t,a}\le B_*$ for $1\le a\le t$.
The exact number of lengths retained, including multiplicity, is
\[
   B_* = 1+\sum_{j=1}^J \nu(j)
              \sum_{\substack{3\le p\le qj^2\\p\ {\rm prime}}}p.
\]
For an explicit estimate, let $\pi(y)$ count the primes through $y$ and
$\vartheta(y)$ sum their logarithms. Every prime in $(2^{i-1},2^i]$
divides $\binom{2^i}{2^{i-1}}$, so summing over dyadic ranges gives
$\vartheta(y)\le4y\ln 2$. By counting the primes through $\sqrt y$
separately, $\pi(y)\le\sqrt y+2\vartheta(y)/\ln y\le 7y/\ln y$
for $y\ge2$, using $\ln y\le\sqrt y$ and $1+8\ln 2<7$.
Each prime in the sum is at most $y$, so
$\sum_{3\le p\le y,\,p\ {\rm prime}}p\le y\pi(y)\le7y^2/\ln y$.
Taking $y=qj^2$ and using $\nu(j)\le\tfrac12\ln(qj^2)$ gives
\[
   B_*\le1+\tfrac72 q^2 \sum_{j=1}^J j^4
       \le1+\tfrac78 q^2 J^5 .
\]
Here the last inequality uses $\sum_{j=1}^J j^4\le J^5/4$ for
$J\ge128$, by the fourth-power sum formula. With $q=2^9$ and
$J=2^7(m+1)$, we have
\[
  2B_*\le 2+\tfrac74 q^2J^5\le 2q^2J^5=2^{54}(m+1)^5 .
\]
The right-hand side is at least eight, so the common bound
$A=\max(8,2B_*)$ in Lemma~\ref{lem:kernel} satisfies the same estimate.

For $0<\theta\le1/t$ the cosines are at least $1/2$, so
$T_t(\theta)\ge t/2$. For $1/t<\theta\le\pi$ set
$x=t\theta/\pi$. For each endpoint $b=\lfloor t/\lambda\rfloor$,
including zero, the sum of the first $b$ cosines is
$\sin((b+1/2)\theta)/(2\sin(\theta/2))-1/2$.
Replacing $b+1/2$ by $t/\lambda$ in the sine costs at most $\pi/4$
after division, since $\sin(\theta/2)\ge\theta/\pi$.
The constant $2B_*$ covers the total error and the terms $-1/2$.
By~\eqref{eq:sines}, $T_t(\theta)\ge1/(2\sin(\theta/2))\ge1/\theta$.
Evenness and continuity now give the required nonnegativity
and the pointwise lower bound. Once $A$ has been computed, the table
rule uses $2t+\sum_{a=1}^t\cos(a\theta)$ whenever $2t\le A$. Its
value is at least $t$, and its constant coefficient is $2t\le A$.
For $2t>A$ the rule uses the table from the truncated series above.
This fixes all tables from the width $m$.

\paragraph{Uniform generation.}
The prime bounds are polynomial in $m$, so trial division suffices.
The numerators of the lengths have $O(m+1)$ bits, and their
denominators have $O(\log(m+2))$ bits. Flooring $t/\lambda$ and
sorting the endpoints yields the step tables without expanding their
frequencies.

For completeness, $\lfloor\ln j\rfloor$ in this procedure can be computed
by exact comparisons of $j$ with $\exp(k)$ for integer
$0\le k\le\lceil\log j\rceil$. For $k\ge1$ put $a=16(k+1)^2$.
Integration by parts gives
\[
 I=\int_0^k e^x\frac{x^a(k-x)^a}{a!}\,dx
   =A_1'e^k-D_1',\qquad A_1',D_1'\in\ZZ.
\]
The endpoint derivatives are integers because the polynomial vanishes
to order $a$ at each endpoint and its remaining coefficients have
denominator dividing $a!$. Integrating over the middle third gives
\[
 0<\frac{k}{3a!}\left(\frac{2k^2}{9}\right)^a
 \le I\le \frac{k e^k}{a!}\left(\frac{k^2}{4}\right)^a<\tfrac12 .
\]
Also $|A_1'|\le (2a+1)(2a)!\,2^a(k+1)^a$ by the endpoint derivative
formula. Since $A_1'\ne0$ and $I<1/2$, the distance from $e^k$ to any
integer $j$ is at least $I/|A_1'|$.
A rational Taylor approximation to $e^k$ with
$O(a\log(a+k+1))$ precision bits, using a sufficiently large
absolute constant, therefore decides the comparison in polynomial time.
The case $k=0$ is an integer comparison. All step tables and the bound
$A$ are thus obtained deterministically in polynomial time.

\section{Optional normalization to a unit coefficient}\label{app:unit}

The main reduction needs only $Q_m(\one,Y)\ne0$. For questions about
multiplicities modulo a prime it matters that $C$ in Lemma~\ref{lem:crt}
can be even. We can make the lowest coefficient of $Q_m(\one,Y)$ equal
to one, with a known exponent. This section can be checked separately.

At one stage fix a prime $p$ and group the indices $d\in(L,N]$ by
$g=d/p^{v_p(d)}$. Write $D_g$ for a nonempty group and
$F_g^*=\prod_{d\in D_g} F_d$. Each group has at most
$b_*=1+\lceil\log B\rceil$ elements, with sum at most $2N$ by geometric
growth. Define
\[
        C_{(p)}=\left(B!/p^{v_p(B!)}\right)^{4RBb_*}.
\]
It is coprime to $p$. Fix $d\in D_g$ and apply the pair identities of
Lemma~\ref{lem:crt} only to indices $e$ outside this group. No ratio is
a power of $p$. Hence for integral polynomial multipliers we have
\[
 A_d\prod_{e\notin D_g}F_e+D'_dF_d
                   =\left(B!/p^{v_p(B!)}\right)^{4RB}.
\]
Multiply these identities over $d\in D_g$. Every term either contains the
outside product or contains $F_g^*$. Multiplying by the unused scalar
powers yields the same identity for $F_g^*$ with right side $C_{(p)}$.
The monic-remainder proof now applies group by group. The coefficient from
one group is integral after scaling by $C_{(p)}$, with at most $2HN$ root
slots. The explicit $p$-free index and successive powers of $p$ list all its
orders in polynomial time. This works also when $p\mid H$. In
Lemma~\ref{lem:numeric}, use the chosen $C_{(p)}$ or a uniform upper
bound on all alternatives. It can exceed the original $C$. Its bit length
is still polynomial.

At one width $m$ take the option of using singleton groups everywhere,
or choose one prime $p$ up to the largest $B_j$ and use that prime in
all stages. Write $c_0=\prod_j C_j$ and $c_p=\prod_j C_{j,(p)}$.
Every prime dividing $c_0$ is in the list and each $c_p$ avoids its own
prime. The integers therefore have gcd one. Iterated extended Euclidean
division gives signed integers $l_i$ with $\sum_i l_i c_i=1$ in polynomial
time. The input integers have polynomial bit length. The products of
at most polynomially many two-input Bézout coefficients retain polynomial
bit length, since each step needs at most the maximum input plus one in
absolute value.

In the local record add the option $i$ and use $l_i$ as signed weight.
Apply the normalization recursively at \emph{every} non-base width.
All options use identical $W_j,P_j,H_j$, list length $J$, number of
digits and the same normalized child filter. Therefore their contributions have common
polynomial factors in~\eqref{eq:child} and the scalar sum replaces
$\prod C_j$ by one. By~\eqref{eq:det}, $D_m(\one,Y)=F_M^{2f}$ has constant
coefficient one. The common product $U$ and each $W_jP_j$ have constant
coefficient one as well. The base case starts with $D_1$. Thus
$Q_m(\one,Y)$ after cancellation is an ordinary polynomial of constant
coefficient one. This statement concerns the resulting polynomial, since
individual paths in~\eqref{eq:unroll} can have negative exponents.
\section{Choosing the masks with an oracle}\label{app:choose}

Here is a direct construction to distinguish \emph{finding} a list from
\emph{checking} one. It is independent of the Laurent polynomial. In the
counting-fibre application below, the main theorem checks the short
exact transcript of this oracle construction.

\begin{proposition}
Fix a base oracle $O$. Suppose a Boolean table $a(x,y)$ on $u$-bit rows
and $v$-bit slots is presented by a signed sum in $\GP^O$. Its entries
are promised to be zero or one. Deterministic polynomial time with a
$\PP^O$ oracle suffices to construct one list of $6(u+1)(v+1)$ affine
masks on the slots, isolating a single one in every nonempty row in at
least one mask. The list takes $O((u+1)(v+1)^2)$ bits.
\end{proposition}
\begin{proof}
Write $t_x=\sum_y a(x,y)$ and let $X_x(S)$ count ones retained by $S$.
Maintain the integer
\[
       D_x=\prod_{S\ \text{already chosen}}(1-X_x(S))^2.
\]
It starts at one, becomes zero upon isolation and stays zero thereafter.
Empty rows retain cost one. These are formal sums, never stored row by row.

Process $R=2^v,2^{v-1},\ldots,1$. At the start of each scale require
\[
       \sum_x D_x\le 2^u,\qquad D_x>0\ \Longrightarrow\ t_x\le R.
\]
This holds initially. Take $j=1+\log R$, $p=2^{-j}$. Choose masks of
the form $Ty+b=0$ over $\mathbb F_2$ with $T$ a $j$ by $v$ Toeplitz
matrix. Under independent fair seed bits the diagonal values
$T_{ik}=d_{i-k}$ and offset bits are independent. For distinct slots
$y,y'$ let $k_0$ be the first nonzero coordinate of $y+y'$.
Fix all diagonals except $d_{i-k_0}$ for $1\le i\le j$. In row $i$
the coefficient of $d_{i-k_0}$ in $T(y+y')$ is one, and the other
contributing diagonals have smaller indices. Thus, in increasing
row order, every prescribed image difference determines the pivot
bits uniquely. The difference is uniform. Given $T$, the offset
makes $Ty+b$ uniform, so it is independent of the difference
$T(y+y')$. The two images are therefore independent and uniform.
For $v=0$ there is one slot and its image is the uniform offset.

For a fresh uniform seed, the hit indicators have mean $p$ and distinct
ones are pairwise independent. Thus $E X_x=\mu_x=p t_x$ and
$E[X_x(X_x-1)]=t_x(t_x-1)p^2$, which give
\[
 \mathbb E(1-X_x)^2=1-\mu_x+\mu_x^2-p\mu_x
                  \le 1-\mu_x/2\quad(D_x>0).
\]
The inequality uses $\mu_x\le1/2$ on the rows with positive cost.
With $w_x=1+\mu_x/2$, the expected multiplier $w_x(1-X_x)^2$
on these rows is at most $1-\mu_x^2/4\le1$.
For $i=1,\ldots,6(u+1)$ choose the next mask by conditional
expectation to obtain
\[
  \sum_x w_x^i D_x(1-X_x(S))^2\le\sum_x w_x^{i-1}D_x .
\]
Then include $S$ in the product for $D_x$. The inequalities telescope
within the scale, leaving total weighted cost at most $2^u$. A row with
$t_x\ge R/2$ has $w_x\ge9/8$. If its integer cost were positive, its
weighted cost alone would be at least $(9/8)^{6(u+1)}>2^u$.
It follows that each such row is isolated. Dropping the weights can only
decrease the total because $w_x\ge1$. This proves both invariants at
the next scale, and at $R=1$ it covers every nonempty row.

Choose each seed in a fixed bit order, breaking ties towards zero. At
each step the two extensions of the current prefix have equally many
completions $z$. The smaller conditional mean is at most the mean
before fixing that bit. Compare the two sums
\[
 \sum_{x,z}(2^{j+1}+t_x)^i D_x(1-X_x(S_z))^2 .
\]
Multiplying by the common denominator $(2^{j+1})^i$ converts $w_x^i$
to the displayed integer weight. Earlier masks are constants during
the comparison. The counts $t_x$ and $X_x(S)$ are gaps relative to $O$,
by summing over slots and computing the mask indicator from its seed.
For the powers and products, use independent signed-sum paths for each
factor. The number of factors and the total path length are polynomial,
including the bits used to sum over $x,z$. Thus the difference of the
two sums is a uniform $\GP^O$ comparison. One strict sign test in
$\PP^O$ per bit suffices. Pairwise independence was used for the full
fresh seed. The bit choices use the averaging identity for conditional
means on the remaining completions.

For $v\ge1$ a seed uses $j+v-1$ diagonal bits and $j$ offset bits.
Since $j\le v+1$, this is at most $3v+1$ bits, which also bounds the
one-bit seed for $v=0$. Storing the masks by these seeds gives the
claimed list size. If there are $\ell$ previous masks, each comparison
sum is at most
$2^{u+3v+1+(v+3)i+2v(\ell+1)}$.
Indeed $t_x,X_x\le 2^v$, and $|1-X_x|\le2^v$. This also bounds the
absolute difference of the two nonnegative sums and gives a uniform
polynomial bit width for recording comparisons.
\end{proof}

Take $a(x,y)=[f(y)=x]$ on valid slots and zero otherwise, for an ordinary
count $f$. A fixed $\PP$-complete oracle suffices to decide each entry.
The list can therefore be constructed in $\mathsf{FP}^{C_2}$.
For a canonical run record \emph{each exact signed comparison difference}
in fixed-width fields along with all decisions. Require a unique
encoding of zero. Replay the seed choices using the recorded differences
and test the sign rule, including the tie rule. Each actual comparison
gap is formed at the resulting explicit prefix. Assign error one on a
format or replay fault. Otherwise sum the squares of the discrepancies
between the recorded and actual differences.
The resulting error lies in $\GP^{\PP}$. It vanishes on exactly the correct full
history, which is unique by induction on the bits. Theorem~\ref{th:main}
reduces this to one $\hist$ instance. This test takes the complete
history as input. For validity of any supplied list use~\eqref{eq:iso}.

\paragraph{Relation to Toda's theorem.}
For a successful common list, the identity
\[
  \ind{\exists y\,a(x,y)=1}=1-\prod_S(1-X_x(S))
\]
gives a Boolean gap relative to $O$ with the masks as constants.
For a fixed number of quantified blocks start with the innermost and
include every free input bit in the row index. Repeat this construction
at each length, using complementation for a universal block.
The constructor queries $\PP^O$, and each resulting gap uses only $O$.
The number of rounds is fixed, so the description remains polynomial.
Summing the last gap over a free witness block and recovering its value
by threshold queries proves the usual inclusion for counts of witnesses
of predicates in $\mathsf{PH}^O$ in $\mathsf{FP}^{\PP^O}$.
The containment is classical. Relevant precedents include randomized
gap simulation by Toda and Ogiwara~\cite{TO} and the stronger
one-function-query reduction of Toda and Watanabe~\cite{TW}.
Our point here is the direct choice of affine masks by the squared
residual, with the signed comparisons available for inspection.

\clearpage


\begin{thebibliography}{99}
\bibitem{BD}
S.~Ben Daniel.
\emph{Causal distance: comparing randomized computations that must be matched in time}.
\href{https://arxiv.org/abs/2612.12703v1}{arXiv:2612.12703v1} (2026).
\bibitem{BDcomp}
S.~Ben Daniel.
\href{https://doi.org/10.20944/preprints202612.0911.v1}{Causal distance: ranks, cuts, counting and queries}.
\emph{Preprints.org}, version~1, 2026.
\bibitem{Belov}
A.~S.~Belov.
\href{https://www.mathnet.ru/eng/fpm88}{New examples of nonnegative trigonometric polynomials with integer coefficients}.
\emph{Fundamentalnaya i Prikladnaya Matematika} \textbf{1} (1995), 581--612.
\bibitem{Beigel}
R.~Beigel.
\href{https://doi.org/10.1007/BF01263422}{Perceptrons, PP, and the polynomial hierarchy}.
\emph{Computational Complexity} \textbf{4} (1994), 339--349.
\bibitem{Green}
F.~Green.
\href{https://doi.org/10.1007/BF01202284}{On the power of deterministic reductions to $\eqp$}.
\emph{Mathematical Systems Theory} \textbf{26} (1993), 215--233.
\bibitem{HO}
L.~A.~Hemaspaandra and M.~Ogihara.
\href{https://doi.org/10.1007/978-3-662-04880-1}{\emph{The Complexity Theory Companion}}.
Springer, 2002.
\bibitem{Wagner}
K.~Wagner.
\href{https://doi.org/10.1007/BF00289117}{The complexity of combinatorial problems with succinct input representation}.
\emph{Acta Informatica} \textbf{23} (1986), 325--356.
\bibitem{FFK}
S.~A.~Fenner, L.~J.~Fortnow and S.~A.~Kurtz.
\href{https://www.sciencedirect.com/science/article/pii/S0022000005800248}{Gap-definable counting classes}.
\emph{Journal of Computer and System Sciences} \textbf{48} (1994), 116--148.
\bibitem{HK}
D.~N.~Hoover and H.~J.~Keisler.
\href{https://doi.org/10.1090/S0002-9947-1984-0756035-8}{Adapted probability distributions}.
\emph{Transactions of the American Mathematical Society} \textbf{286} (1984), 159--201.
\bibitem{BBP}
D.~Bartl, M.~Beiglb\"ock and G.~Pammer.
\href{https://doi.org/10.4171/JEMS/1554}{The Wasserstein space of stochastic processes}.
\emph{Journal of the European Mathematical Society} \textbf{28} (2026), 393--454.
\bibitem{BBBE}
J.~Backhoff-Veraguas, D.~Bartl, M.~Beiglb\"ock and M.~Eder.
\href{https://doi.org/10.1007/s00440-020-00993-8}{All adapted topologies are equal}.
\emph{Probability Theory and Related Fields} \textbf{178} (2020), 1125--1172.
\bibitem{BK}
A.~S.~Belov and S.~V.~Konyagin.
\href{https://doi.org/10.1070/IM1996v060n06ABEH000095}{An estimate of the free term of a non-negative trigonometric polynomial with integer coefficients}.
\emph{Izvestiya: Mathematics} \textbf{60} (1996), 1123--1182.
\href{https://www.mathnet.ru/eng/im95}{English full-text record}.
\href{https://www.mathnet.ru/rus/im95}{Russian original},
\emph{Izv. RAN. Ser. Mat.} \textbf{60} (1996), no.~6, 31--90.
\bibitem{Toran}
J.~Tor\'an.
\href{https://doi.org/10.1145/116825.116858}{Complexity classes defined by counting quantifiers}.
\emph{Journal of the ACM} \textbf{38} (1991), 753--774.
\bibitem{FMM}
H.~Fournier, G.~Malod and S.~Mengel.
\href{https://webusers.imj-prg.fr/~herve.fournier/publications/monomials.pdf}{Monomials in arithmetic circuits: complete problems in the counting hierarchy}.
Extended version, 2013. Conference version in STACS 2012, 362--373.
\bibitem{VV}
L.~G.~Valiant and V.~V.~Vazirani.
\href{https://doi.org/10.1016/0304-3975(86)90135-0}{NP is as easy as detecting unique solutions}.
\emph{Theoretical Computer Science} \textbf{47} (1986), 85--93.
\bibitem{TO}
S.~Toda and M.~Ogiwara.
\href{https://doi.org/10.1137/0221023}{Counting classes are at least as hard as the polynomial-time hierarchy} (1992).
\bibitem{TW}
S.~Toda and O.~Watanabe.
\href{https://doi.org/10.1016/0304-3975(92)90369-Q}{Polynomial-time 1-Turing reductions from $\#\mathsf{PH}$ to $\#\mathsf P$} (1992).
\end{thebibliography}
\end{document}